\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,xcolor}
\usepackage{microtype,tikz}
\usetikzlibrary{arrows.meta}
\def\LeanURL{}
\usepackage[colorlinks,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{13,73,85}
\definecolor{accent}{RGB}{169,74,25}
\definecolor{muted}{RGB}{76,85,90}
\hypersetup{linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The two-point function for nearest-neighbor bond percolation in dimensions d \unichar{"2265} 7},
 pdfauthor={Tianyi Bai, Tom Hutchcroft, Yucheng Liu, Yuval Peres}}
\setlist{leftmargin=*,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{corollary}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[thm]{Definition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Pp}{\mathbb P}
\newcommand{\PP}{\mathbb P}
\newcommand{\disj}{\mathbin{\square}}
\newcommand{\supnorm}[1]{\lVert#1\rVert_\infty}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\calD}{\mathcal D}
\newcommand{\calR}{\mathcal R}
\newcommand{\CC}{\mathcal C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cG}{\mathcal G}
\newcommand{\cP}{\mathcal P}
\newcommand{\cO}{\mathcal O}

\newcommand{\cC}{\CC}
\newcommand{\nn}{\mathcal N}
\newcommand{\pc}{p_{\rm c}}
\newcommand{\pb}{p_{\rm b}}
\newcommand{\pu}{p_{\rm u}}
\newcommand{\la}{\lambda}
\newcommand{\sig}{\sigma}
\newcommand{\eps}{\varepsilon}
\newcommand{\wh}{\widehat}
\newcommand{\wc}{\check}
\newcommand{\conn}{\longleftrightarrow}
\newcommand{\adj}{\sim}
\newcommand{\suma}{\sum_{i\adj0}}
\newcommand{\off}{\mathrm{off}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.25em#1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\quad}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\lemr}[1]{Lemma~\ref{#1}}

\title{The two-point function for nearest-neighbor\\
bond percolation in dimensions \(d\ge 7\)}
\author{Tianyi Bai\textsuperscript{1}, Yuval Peres\textsuperscript{2} \\[5pt]
\begin{minipage}{0.92\textwidth}\centering\footnotesize
\textsuperscript{1}State Key Laboratory of Mathematical Sciences, Academy of Mathematics and Systems Science, Chinese Academy of Sciences, Beijing, China.\quad
\href{mailto:tianyi.bai73@amss.ac.cn}{\nolinkurl{tianyi.bai73@amss.ac.cn}}
\\[3pt]
\textsuperscript{2}Beijing Institute of Mathematical Sciences and Applications, Beijing, China.\quad
\href{mailto:yperes@gmail.com}{\nolinkurl{yperes@gmail.com}}
\end{minipage}}
\date{\vspace{-1.4em}}
\begin{document}
\maketitle
\begin{abstract}
For nearest-neighbor Bernoulli bond percolation on \(\mathbb Z^d\) we prove that the
critical two-point function is of order \((1+\|x\|_\infty)^{2-d}\) in dimensions
seven through ten. Together with the theorem of Fitzner and van der Hofstad,
this covers every \(d\ge 7\). We obtain a two-sided Fourier estimate by restoring
deleted vertices in a percolation configuration and bounding the resulting
expansion of the convolution inverse. The proof includes finite rational
calculations. To pass to pointwise bounds we cut a shortest open path at
five locations and count meetings of two independent clusters.
The same meeting estimate shows that, in the subcritical scaling window,
increasing the parameter by \(h\) increases the connection probability to
a point at distance \(r\) by order \(h r^{4-d}\).
\end{abstract}

\section{Introduction}\label{sec:intro}

Each nearest-neighbor edge of \(\Z^d\) is open independently with probability
\(p\). Write \(\PP_p\) for the resulting law and \(x\conn y\) for connection
by a finite open path. Let \(C_p(x)\) be the open cluster of \(x\), including
\(x\) itself, and put
\[
  \pc=\inf\{p:\PP_p(|C_p(0)|=\infty)>0\},\qquad
  \tau_p(x)=\PP_p(0\conn x),\qquad
  \chi_p=\sum_x\tau_p(x).
\]
We use \(R_x=1+\|x\|_\infty\). The constants implicit in \(\asymp\) and
\(\lesssim\) may depend on \(d\).

\begin{theorem}\label{th:main}
For \(7\le d\le10\) there exist \(0<c_d\le C_d<\infty\) such that
\begin{equation*}\tag{MF}\label{eq:mf}
   c_d R_x^{2-d}\le\tau_{\pc}(x)\le C_d R_x^{2-d}
                       \qquad(x\in\Z^d).
\end{equation*}
\end{theorem}

Fitzner and van der Hofstad \cite[Theorem~1.4]{FH} proved the corresponding
asymptotic for \(d\ge11\). Thus \eqref{eq:mf} holds for all \(d\ge 7\).
The power \(2-d\) is the decay exponent of the simple random walk Green
function. In particular, \eqref{eq:mf} implies the triangle condition
\(\sum_{x,y}\tau_{\pc}(x)\tau_{\pc}(y-x)\tau_{\pc}(y)<\infty\).
We will obtain this summability before deriving the pointwise estimate.

How much does a small change of \(p\) affect an individual connection?
We give a bound uniform in both parameters, including when their difference
is much smaller than \(R_x^{-2}\).

\begin{theorem}\label{th:increments}
Let \(d\ge 7\) and \(0<M<\infty\). Uniformly for \(x\ne0\) and
\(\pc/2\le p<q\le\pc\) with \((\pc-p)R_x^2\le M\),
\begin{equation}\label{eq:window}
   \tau_p(x)\asymp_{d,M}R_x^{2-d},
   \qquad
   \tau_q(x)-\tau_p(x)\asymp_{d,M}(q-p)R_x^{4-d}.
\end{equation}
In particular, for all \(0\le p\le\pc\) and \(x\ne0\),
\begin{equation}\label{eq:deficit}
    1-\frac{\tau_p(x)}{\tau_{\pc}(x)}
       \asymp_d\min\{1,(\pc-p)R_x^2\}.
\end{equation}
\end{theorem}

For \(q=\pc\), the upper bound on the increment is
\cite[Lemma~4.7]{HMS}. The lower bound follows by retaining the pivotal
term in the meeting estimate used to prove Theorem~\ref{th:main}.
Only \eqref{eq:mf} is needed as input for the argument in
Section~\ref{sec:increments}.

\begin{corollary}[Using Blanc-Renaudie \cite{BR}]\label{cor:amplitude}
For every \(d\ge 7\) there is \(A_d>0\) such that
\[
       \tau_{\pc}(x)\sim A_d\|x\|_2^{2-d}
            \qquad \text{as }\|x\|_2\to\infty .
\]
\end{corollary}
\begin{proof}
With one constant \(C\) independent of \(p<\pc\), monotonicity and
\eqref{eq:mf} give \(\tau_p(x)\le C\max(1,\|x\|_2)^{2-d}\) for all \(x\).
Since \(\chi_p\to\infty\) as \(p\uparrow\pc\), we may choose a single
\(p_0<\pc\) with \(\chi_{p_0}\ge f(C)\) for the function in
\cite[Theorem~1.1]{BR} with range \(L=1\). The implication from (a) to (b)
in that theorem gives the assertion.
\end{proof}

\subsection{Related work}
The lace expansion of Hara and Slade \cite{HS} established mean-field
behavior for nearest-neighbor percolation in sufficiently high dimensions
and for sufficiently spread-out percolation above six dimensions.
For the latter models Hara, van der Hofstad and Slade \cite{HHS} obtained
the critical two-point asymptotic. Duminil-Copin and Panis \cite{DCP}
gave a different proof of two-sided pointwise bounds in the sufficiently
spread-out regime. For nearest neighbors, the non-backtracking lace
expansion of Fitzner and van der Hofstad \cite{FH} reached dimension eleven.
Bai and Peres \cite{BP} give a computer-assisted proof of the asymptotic
in dimension ten and treat several finite-range models. We include dimension
ten here because it admits the same proof as dimensions eight and nine.

Recent computer-assisted arguments for the triangle condition include
Graham \cite{Graham} in dimension ten and Qiu \cite{Qiu} in dimensions
nine and ten. Independently, Chen and Zhong \cite{CZ} give a candidate
proof of the triangle condition in all dimensions \(d>6\), with explicit
numerical bounds. Their expansion and ours both use the identity obtained
by restoring deleted vertices, cf.\ \cite[Lemma~3]{CZ}. Their estimates
separate the signs of the coefficients of the convolution inverse.
Here we test the inverse against a frequency weight and a modification
of that weight by the three-fold convolution of \(\tau_p\). The modification
cancels a term involving \(\tau_p^2\) that is costly in dimension seven.

Ahmed Bou-Rabee \cite{AO} informed us of an independent AI-assisted
argument for the asymptotic in Corollary~\ref{cor:amplitude} in dimensions
eight, nine and ten. Our proofs are independent of both this argument
and the estimates of \cite{CZ}.

Hutchcroft, Michta and Slade \cite{HMS} derive subcritical upper bounds
with exponential decay from the critical two-point estimate.
Chatterjee, Chinmay, Hanson and Sosoe \cite[Corollary~1]{CCHS} identify
a limiting ratio in the scaling window under their hypotheses.
Blanc-Renaudie \cite[Theorems~1.5--1.7]{BR} gives sharp asymptotics for
several near-critical quantities assuming the critical asymptotic.
Our proof of \eqref{eq:window} bounds increments directly, without
subtracting two asymptotic formulas. For an application of \eqref{eq:mf}
to invasion percolation and the minimal spanning forest, see
\cite[Theorem~1.2]{BGP}.

\subsection{Outline}
Section~\ref{sec:comparison} states the Fourier estimate, Theorem~\ref{thm:A}.
It controls convolution powers and the second moment. A pointwise
inequality between Fourier transforms need not survive inversion, so we
use the geometry of open paths to return to position space.
Section~\ref{sec:meeting} compares two independent clusters, keeping track
of the first time a path in one cluster enters the other.
Section~\ref{sec:cuts} uses five cuts of a shortest path for the upper bound.
Section~\ref{sec:finish} starts with a lower bound on a seven-fold
convolution and removes one factor at a time. Section~\ref{sec:increments}
then proves Theorem~\ref{th:increments}.

Section~\ref{sec:fourierproof} proves Theorem~\ref{thm:A} from estimates on the
convolution inverse. The appendices derive these estimates, including
the finite comparisons in dimensions seven through ten. The two main
theorems have direct proofs independent of \cite{BR}.

\section{A reciprocal estimate and its consequences}\label{sec:comparison}

Throughout Sections~\ref{sec:comparison}--\ref{sec:finish} let
\(7\le d\le10\). Couple all parameters by giving the edges independent
uniform labels in \([0,1]\), declaring an edge open at \(p\) when its label
is at most \(p\). A connection has a finite witness, so \(\tau_p(x)\)
increases to \(\tau_{\pc}(x)\) as \(p\uparrow\pc\).

We write \(D=2d\) for the degree, \(\nn\) for the neighbors of \(0\),
\(J=\mathbf1_{\nn}/D\), and \(\delta=\mathbf1_{\{0\}}\). Our conventions
for convolution and Fourier transformation are
\[
 (f*g)(x)=\sum_y f(y)g(x-y),\qquad
 \wh f(k)=\sum_x f(x)e^{\mathrm i k\cdot x},\qquad
 h^\vee(x)=\int_{\T^d}h(k)e^{-\mathrm i k\cdot x}\,dk .
\]
The measure on \(\T^d=[-\pi,\pi]^d\) with opposite faces identified is
normalized to have mass one. We also use \(\wc h=h^\vee\) and \(f^{*j}\)
for the \(j\)-fold convolution, with \(f^{*0}=\delta\).
Let \(|x|=\|x\|_2\). We keep \(\|x\|_\infty\) explicit.

We use the van den Berg--Kesten inequality \cite{BK} in the following form.
For increasing events \(A,B\), the event \(A\disj B\) is witnessed by
disjoint sets of open edges. Its probability is at most
\(\PP_p(A)\PP_p(B)\). This bound iterates since the union of disjoint
witnesses certifies disjoint occurrence. We apply it to finite paths
and pass from finite boxes to the lattice by exhaustion. We also use
positive association for independent Bernoulli variables \cite{Harris}.

By sharpness \cite{DCT}, for \(0<p<\pc\) the connection probability decays
exponentially in the distance. In particular
\begin{equation}\label{eq:sharp}
   \chi_p<\infty\quad (p<\pc),\qquad \chi_p\longrightarrow\infty
                                    \quad(p\uparrow\pc).
\end{equation}
For the second assertion, if \(\chi_{\pc}<\infty\) then
\(D\sum_{\supnorm{x}=n}\tau_{\pc}(x)<1\) for large \(n\).
Replace the probabilities in this sum by connections inside the box
\(\Lambda_n=[-n,n]^d\cap\Z^d\). The strict inequality then persists at
some \(p>\pc\) by continuity. For \(m>n\), splitting a path to distance
\(m\) at its first exit from \(\Lambda_n\) and using BK bounds the
probability of reaching distance \(m\) by that same factor times the
probability of reaching distance \(m-n-1\). Iteration rules out an
infinite cluster at \(p\), a contradiction. If \(\pc=1\), divergence
at \(\pc\) is immediate. Monotone convergence gives the stated limit.

For \(p<\pc\) let \(X_p=\wh\tau_p\) and put
\[
 \la(k)=\wh J(k)=d^{-1}\sum_{i=1}^d\cos k_i,\qquad
 \sig(k)=1-\la(k).
\]
Reflection symmetry gives \(X_p(k)=\sum_x\tau_p(x)\cos(k\cdot x)\) and
\(X_p(0)=\chi_p\).

\begin{theorem}\label{thm:A}
For \(7\le d\le10\) there exists \(\pb\in(0,\pc)\) such that for every
\(\pb\le p<\pc\) and all \(k\in\T^d\), \(X_p(k)>0\) and
\begin{equation}\label{eq:box}
    \frac{\sigma(k)}2\le
     \frac{1}{X_p(k)}-\frac1{\chi_p}\le 2\sigma(k).
\end{equation}
\end{theorem}
We prove this in Section~\ref{sec:fourierproof}, with
\(\pb=1/(2d-1)\). For the spatial argument fix any \(\pb\) as in
Theorem~. The inequalities may equivalently be written as
\[
 \frac{1}{\chi_p^{-1}+2\sigma(k)}\le X_p(k)
 \le\frac{1}{\chi_p^{-1}+\sigma(k)/2}.
\]
We will use both sides of \eqref{eq:box}. The lower bound on
the reciprocal difference controls convolutions. For \(k\ne0\),
\begin{equation}\label{eq:ir}
 0<X_p(k)\le\min\left\{\chi_p,\frac2{\sigma(k)}\right\}.
\end{equation}
The upper bound on the reciprocal difference controls the second
moment. For all \(k\),
\begin{equation}\label{eq:secondstart}
 \chi_p-X_p(k)=\chi_p X_p(k)
  \left(\frac1{X_p(k)}-\frac1{\chi_p}\right)
  \le 2\chi_p^2\sigma(k).
\end{equation}
For the \(i\)-th coordinate vector \(e_i\),
\(\sigma(te_i)=(1-\cos t)/d\). Dividing \eqref{eq:secondstart}
by \(t^2\) will give a bound on \(\sum_x x_i^2\tau_p(x)\).

\subsection{Convolution powers}\label{sec:bounds}
Let \(c,C\) denote positive constants which can change from line to line.
\begin{lemma}\label{lem:grid}
For \(7\le d\le10\) and \(\pb\le p<\pc\),
\begin{equation}\label{eq:grid}
 \tau_p^{*3}(0)\le C,\qquad
 \sup_x \tau_p^{*6}(x)\le C\chi_p^{6-d/2}.
\end{equation}
\end{lemma}

\begin{proof}
For \(z\in\Z^d\), integrating \(e^{\mathrm i k\cdot z}\) gives
\(\mathbf1_{\{z=0\}}\). Absolute convergence allows us to
expand the \(j\)-th power and integrate term by term, so
\[
 \tau_p^{*j}(x)=\int X_p(k)^j\cos(k\cdot x)\le\int X_p(k)^j.
\]
We used \(X_p>0\). With \(t:=\supnorm{k}\),
\(1-\cos t\ge2t^2/\pi^2\) gives
\(\sigma(k)\ge2t^2/(d\pi^2)\). By \eqref{eq:ir},
\(X_p(k)\le C\min\{\chi_p,t^{-2}\}\) for \(t>0\).
The cube \(\{\supnorm{k}\le t\}\) has normalized volume \((t/\pi)^d\)
for \(0\le t\le\pi\). Thus
\begin{align*}
 \int X_p(k)^3 &\le C\int_0^\pi t^{d-7}\,dt\le C,\\
 \int X_p(k)^6 &\le C\int_0^\pi t^{d-1}\min\{\chi_p^6,t^{-12}\}\,dt\\
 &\le C\chi_p^{6-d/2}
   \int_0^\infty u^{d-1}\min\{1,u^{-12}\}\,du\le C\chi_p^{6-d/2}.
\end{align*}
We substituted \(u:=t\sqrt{\chi_p}\). The bounds use \(d>6\) and \(d<12\), respectively.
\end{proof}

\paragraph{The triangle condition.}
We have \(\tau_p(x)\uparrow\tau_{\pc}(x)\) as \(p\uparrow\pc\),
since each connection has a finite witness and almost surely no
label equals \(\pc\). By monotone convergence and \eqref{eq:grid},
\begin{equation}\label{eq:triangle}
 \tau_{\pc}^{*3}(0)
 =\sum_{x,y}\tau_{\pc}(x)\tau_{\pc}(y-x)\tau_{\pc}(-y)<\infty .
\end{equation}
We will derive the standard susceptibility estimate
\cite[(1.1)]{Hct} from the meeting bound in the next section,
\begin{equation}\label{eq:susc}
 \frac{c}{\pc-p}\le\chi_p\le\frac{C}{\pc-p}
             \qquad(\pb\le p<\pc).
\end{equation}

\section{Meetings of two independent clusters}\label{sec:meeting}

The expected number of sites common to independent clusters at \(0\) and
\(x\) is \(\tau_p^{*2}(x)\). To relate this to \(\tau_q(x)\) we group
the common sites by the first point of entry into the cluster of \(0\).
Keeping the number of pivotals in this argument gives an estimate on
the increment as well. The next lemma works in every dimension.

Let \(0\le p<q\le\pc\), \(R\) be a nonnegative integer,
nonnegative integer, \(\Lambda_R:=\{z\in\Z^d\mid\supnorm{z}\le R\}\)
and \(B_R:=|\Lambda_R|=(2R+1)^d\).

\begin{lemma}\label{lem:glue}
Write \(T=\tau_q\), \(V(z)=T(z)\mathbf1_{\{\supnorm{z}>R\}}\) and
\(g(y)=T(y)(T*V)(y)\). For \(x\in\Z^d\),
\begin{align}
 \tau_p^{*2}(x)
 &\le B_R T(x)+2B_R\frac{\tau_q(x)-\tau_p(x)}{q-p}
                     +(g*T^{*2})(x) \label{eq:diffglue}\\
 &\le \frac{3B_R}{q-p}\,T(x)+(g*T^{*2})(x).
                  \label{eq:glue}
\end{align}
At \(q=\pc\) the sums are interpreted in \([0,\infty]\).
\end{lemma}

\begin{proof}
Start with a finite set of lattice edges, all other edges closed.
Write \(\PP_t^{\rm f}\) for this law and put
\(\tau_t^{\rm f}(u,v):=\PP_t^{\rm f}(u\conn v)\).
As a function of the individual edge probabilities this is
affine in each coordinate, with partial derivative equal to
the probability that switching the edge changes the event.
Such an edge is called pivotal. Summing these partial derivatives
and using the mean value theorem, choose \(t\in(p,q)\) so that
\[
 \sum_e\PP_t^{\rm f}(e\text{ pivotal for }0\conn x)
 =\frac{\tau_q^{\rm f}(0,x)-\tau_p^{\rm f}(0,x)}{q-p}.
\]

Let \(A\) be the cluster of \(0\) in one \(t\)-sample and
\(A'\) the cluster of \(x\) in an independent one. Count common
sites \(z\). For each such site take a simple open path in the second
sample from \(x\) to \(z\), and let \(y\) be its first site in \(A\).

Consider first \(\supnorm{z-y}\le R\). If \(x\in A\), then
\(y=x\) and there are at most \(B_R\) choices of \(z\).
Otherwise the path enters \(A\) at an edge \(e:=\{u,y\}\) from
\(u\notin A\). For an upper bound discard the requirement that
\(e\) itself be open in the second sample. We need only
\(y\in A\) and \(x\conn u\) off \(A\) in that sample.

Fix the oriented entry edge \((u,y)\). Sum over possible values
\(S\) of \(A\). Independence gives the left side below for this relaxed
event. Specifying \(A=S\) uses only edges touching \(S\), so the
edges off \(S\) also have their original product law in the first
sample. We may therefore use just that sample,
\begin{align*}
 &\sum_{\substack{S\ni y\\ x,u\notin S}}
 \PP_t^{\rm f}(A=S)\,\PP_t^{\rm f}(x\conn u\text{ off }S)\\
 &\qquad=\PP_t^{\rm f}(y\in A,\ x,u\notin A,\ x\conn u\text{ off }A)\\
 &\qquad\le\PP_t^{\rm f}(e\text{ pivotal for }0\conn x).
\end{align*}
On the event in the middle line, \(e\) is closed and opening it
connects \(0\) to \(x\).
There are at most \(2B_R\) choices of \(z\) near either endpoint of
each \(e\). Thus the expected number of near meetings is at most
\[
 B_R T(x)+2B_R\frac{\tau_q^{\rm f}(0,x)-\tau_p^{\rm f}(0,x)}{q-p}.
\]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.48cm,y=.48cm,font=\small,line cap=round,line join=round]
 \foreach \i in {0,...,12}
   \foreach \j in {0,...,6} \fill[muted!22] (\i,\j) circle(.6pt);
 \draw[ink,line width=1.35pt] (6,0)--(8,0)--(8,2)--(10,2)--(10,4)
   (8,2)--(5,2) (8,1)--(9,1) (10,3)--(12,3)--(12,4) (11,3)--(11,2)
   (7,2)--(7,3) (6,0)--(6,1) (10,4)--(11,4);
 \foreach \i/\j in {6/0,7/0,8/0,8/1,8/2,9/2,10/2,10/3,10/4,7/2,6/2,5/2,
   9/1,11/3,12/3,12/4,11/2,7/3,6/1,11/4}
    \fill[ink] (\i,\j) circle(1.85pt);
 \draw[accent,line width=1.35pt] (0,1)--(2,1)--(2,3)--(3,3)--(3,2)--(4,2)
   (5,2)--(5,5)--(7,5)--(7,6)--(9,6)--(9,4)--(10,4);
 \foreach \i/\j in {0/1,1/1,2/1,2/2,2/3,3/3,3/2,4/2,5/3,5/4,5/5,
    6/5,7/5,7/6,8/6,9/6,9/5,9/4}
    \fill[accent] (\i,\j) circle(1.85pt);
 \draw[accent,densely dashed,thick] (4,2)--(5,2);
 \foreach \i/\j in {5/2,10/4} \draw[accent,line width=.9pt] (\i,\j) circle(3.05pt);
 \node[below] at (0,1) {\(x\)};
 \node[below] at (6,0) {\(0\)};
 \node[below] at (4,2) {\(u\)};
 \node[below] at (5,2) {\(y\)};
 \node[above] at (4.4,2.02) {\(e\)};
 \node[above] at (8,2) {\(b\)};
 \node[above] at (10,4) {\(z\)};
 \draw[ink,line width=1.35pt] (14,5)--(15,5);
 \node[right] at (15.2,5) {Cluster \(A\) in sample one};
 \draw[accent,line width=1.35pt] (14,3.7)--(15,3.7);
 \node[right] at (15.2,3.7) {Path from \(x\) in sample two};
 \draw[accent,densely dashed,thick] (14,2.4)--(15,2.4);
 \node[right] at (15.2,2.4) {Edge omitted in the near bound};
\end{tikzpicture}
\caption{The two clusters meet at \(y\) and \(z\), with \(\supnorm{z-y}=5\).
The path up to \(u\) uses only edges off \(A\).}\label{fig:meet}
\end{figure}

For a far meeting, \(\supnorm{z-y}>R\). The path in the second
sample gives \((x\conn y)\disj(y\conn z)\). In the first sample
\(0,y,z\) lie in \(A\). A tree joining them contains edge-disjoint
paths to a common branch point \(b\), so we have
\((0\conn b)\disj(b\conn y)\disj(b\conn z)\). An arm may have
length zero. By independence and BK, the expected number of
far meetings is at most
\begin{align*}
 &\sum_{y,z,b} T(b)\,T(y-b)\,T(z-b)\,T(x-y)\,V(z-y)\\
 &\hspace{2em}=\sum_{y,b}T(b)\,g(y-b)\,T(x-y)=(g*T^{*2})(x).
\end{align*}
We used the unrestricted probabilities at \(q\) as upper bounds
and summed first over \(z\). Independence and \(t>p\) give
\[
 \mathbb E_t^{\rm f}[|A\cap A'|]=\sum_z\tau_t^{\rm f}(0,z)\tau_t^{\rm f}(x,z)
                   \ge \sum_z\tau_p^{\rm f}(0,z)\tau_p^{\rm f}(x,z).
\]
Pass to the limit along an exhaustion by finite edge sets.
The finite-volume probabilities on each side converge to the corresponding
lattice probabilities. In the sum on the left use monotone convergence.
This proves \eqref{eq:diffglue}. For \eqref{eq:glue} use \(q-p\le1\) and
\(\tau_q(x)-\tau_p(x)\le T(x)\).
\end{proof}

\subsection{Susceptibility}
For the rest of this section take \(q<\pc\).
We bound the change in the parameter needed to double \(\chi\).
By symmetry and \eqref{eq:triangle},
\begin{equation}\label{eq:g}
 \sum_y g(y)=(V*T^{*2})(0)
 \le\sum_{\substack{\supnorm{u}>R\\ v\in\Z^d}}
 \tau_{\pc}(u)\tau_{\pc}(v-u)\tau_{\pc}(-v)
 \xrightarrow[R\to\infty]{}0 .
\end{equation}
Choose \(R\) so this bound is at most \(\frac18\). Put \(b:=3B_R\).
Summing \eqref{eq:glue} in \(x\) gives
\[
 \chi_p^2\le \frac{b}{q-p}\chi_q+\frac18\chi_q^2 .
\]
For the opposite inequality, observe that a pivotal edge for
\(0\conn z\) has an orientation \((u,v)\) such that, even with
that edge deleted, \((0\conn u)\disj(v\conn z)\) holds.
Apply the same derivative identity and BK at \(p<t<q\), then
let the finite edge sets increase to the lattice. Monotonicity gives
\begin{align}
 \tau_q(z)-\tau_p(z)&\le(q-p)\sum_u\sum_{v\sim u}T(u)T(z-v),
                  \label{eq:russo}\\
 \chi_q-\chi_p&\le 2d(q-p)\chi_q^2 .\notag
\end{align}
The first of these inequalities is also valid at \(q=\pc\) by passage
to the limit. The second gives continuity of \(\chi\) on compact
subcritical intervals.
By \eqref{eq:sharp}, for each \(0<p<\pc\) we can choose \(q\) such that \(\chi_q=2\chi_p\).
Substituting in the bounds on \(\chi_p^2\) and \(\chi_q-\chi_p\) gives
\[
  \frac{1}{8d\chi_p}\le q-p\le\frac{4b}{\chi_p}.
\]
Iterate with \(p_0:=p\) and \(\chi_{p_{n+1}}=2\chi_{p_n}\).
Then \(p_n\uparrow\pc\), since \(\chi\) is finite below \(\pc\).
Summing the intervals gives
\[
 \frac{1}{8d}\sum_{n\ge0}\frac{2^{-n}}{\chi_p}
 \le\pc-p=\sum_{n\ge0}(p_{n+1}-p_n)
 \le 4b\sum_{n\ge0}\frac{2^{-n}}{\chi_p},
\]
which proves \eqref{eq:susc}.

\subsection{Two estimates at the diffusive scale}
\begin{lemma}\label{lem:distance}
For an integer \(r\ge1\), put \(q_r:=1-\frac1{2r^2}\) and
\(p_r:=\max\{\pb,q_r\pc\}\). Then
\begin{equation}\label{eq:distance}
 \sup_x\tau_{p_r}^{*6}(x)\le C r^{12-d},\qquad
 \sum_x\left(1+\frac{\supnorm{x}^2}{r^2}\right)\tau_{p_r}(x)\le C r^2 .
\end{equation}
\end{lemma}

\begin{proof}
We have \(\pc-p_r=\min\{\pc-\pb,\frac{\pc}{2r^2}\}\), so
\(\chi_{p_r}\le C r^2\) by \eqref{eq:susc}. Hence \eqref{eq:grid} gives
\(\sup_x\tau_{p_r}^{*6}(x)\le C(r^2)^{6-d/2}=C r^{12-d}\).

For the weighted sum, take \(p:=p_r\). Along the \(i\)-th coordinate, \eqref{eq:secondstart} gives
\[
 \sum_x \tau_p(x)(1-\cos(t x_i))
    =\chi_p-X_p(te_i)
    \le \frac{2\chi_p^2}d(1-\cos t)
    \le \frac{t^2\chi_p^2}d \qquad (0<t\le\pi).
\]
Divide by \(t^2\) and use Fatou's lemma as \(t\downarrow0\).
Summing over \(i\) gives
\(\sum_x\supnorm{x}^2\tau_p(x)\le 2\chi_p^2\le C r^4\),
as required.
\end{proof}

\section{Five cuts of a shortest path}\label{sec:cuts}

\begin{definition}\label{def:intrinsic}
For an integer \(n\ge1\) define
\[
 \mu_n(x):=\PP_{\pc}\bigl(\text{there is an open path from \(0\) to
 \(x\) of length at most \(n\)}\bigr).
\]
We allow paths of length zero, so \(\mu_n(0)=1\).
\end{definition}

We need a bound on \(\mu_{4n}(x)-\mu_n(x)\), the probability that
the shortest open path has length in \((n,4n]\). We will cut such a
path into \(6\) pieces, each of length at most \(n\).
Since \(2\cdot6>d\), Lemma~\ref{lem:grid} bounds the resulting convolution.
We use thinning to move below \(\pc\) and disjoint occurrence to get a
product bound for the pieces.

\paragraph{Thinning.}
After sampling at \(\pc\), keep each open edge independently with
probability \(q\in[0,1]\). This gives percolation at \(q\pc\).
When there is a path as in the definition of \(\mu_n\), select one
by a fixed ordering of the finitely many candidates before thinning.
Conditionally on the original configuration, this path survives with
probability at least \(q^n\). Thus, as in \cite[p.~298]{Sap},
\[
 q^n\mu_n(x)\le\tau_{q\pc}(x).
\]
For \(n:=r^2\), take \(q:=q_r=1-\frac{1}{2r^2}\)
from Lemma~\ref{lem:distance}. We have
\(q_r^{r^2}\ge1-r^2(1-q_r)=\frac12\) and \(q_r\pc\le p_r\), so
\begin{equation}\label{eq:thin}
 \mu_{r^2}(x)\le 2\tau_{p_r}(x).
\end{equation}

\subsection{Counting choices of the cuts}
\begin{lemma}\label{lem:cuts}
For every \(n\ge1\) and \(x\in\Z^d\),
\begin{equation}\label{eq:fivecuts}
 n^5\bigl(\mu_{4n}(x)-\mu_n(x)\bigr)
    \le 12^5\,\mu_n^{*6}(x).
\end{equation}
\end{lemma}

\begin{proof}
When the shortest open path has length \(\ell\in(n,4n]\),
fix one such path \(0=v_0,\ldots,v_\ell=x\). It is simple.
Each of the \(5\) cuts can move within a short interval.
Take \(t_0:=0\), \(t_6:=\ell\) and choose
\begin{equation}\label{eq:times}
 t_i:=\left\lfloor\frac{i\ell}{6}\right\rfloor+a_i,\qquad
 a_i\in\{0,\ldots,\lfloor n/12\rfloor\},\quad 1\le i\le5 .
\end{equation}
The gaps satisfy
\[
 0\le\lfloor\ell/6\rfloor-\lfloor n/12\rfloor
 \le t_i-t_{i-1}
 \le\lceil\ell/6\rceil+\lfloor n/12\rfloor
 \le \lceil 3n/4\rceil\le n .
\]
A zero gap just gives a path with no edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.174cm,y=1cm,>=Stealth,font=\small]
 \draw[muted,thick] (0,0)--(79,0);
 \foreach \i in {1,2,3,4,5}{
   \draw[ink!17,line width=9pt,line cap=round] (13*\i,0)--(13*\i+2,0);
   \foreach \a in {0,1,2}
     \fill[ink] (13*\i+\a,0) circle(1.15pt);
 }
 \foreach \t/\i in {14/1,28/2,39/3,54/4,66/5}{
   \fill[accent] (\t,0) circle (2.35pt);
   \node[above=3pt,text=accent] at (\t,0) {\(t_{\i}\)};
   \node[below=3pt,text=muted] at (\t,0) {\(\t\)};
 }
 \foreach \t/\v in {0/0,79/x}{
   \fill (\t,0) circle (1.8pt);
   \node[above=3pt] at (\t,0) {\(\v\)};
   \node[below=3pt,text=muted] at (\t,0) {\(\t\)};
 }
 \draw[<->,ink] (28,.84)--node[above]{\(11\) edges}(39,.84);
\end{tikzpicture}
\caption{Path indices for \(n=24\) and \(\ell=79\). Each shaded interval has
three possible cuts. The marked choice, one of \(3^5=243\), gives lengths
\(14,14,11,15,12,13\).}\label{fig:cuts}
\end{figure}

Each choice gives \(6\) edge-disjoint open paths with successive
displacements \(y_i:=v_{t_i}-v_{t_{i-1}}\).
The tuple \((y_1,\ldots,y_6)\) recovers all the cut vertices from the
partial sums \(v_{t_i}=\sum_{j\le i}y_j\), hence the times by simplicity.
We obtain \((1+\lfloor n/12\rfloor)^5\) distinct tuples.

For each tuple \(\mathbf y:=(y_1,\ldots,y_6)\) summing to \(x\),
let \(E_{\mathbf y}\) be the event of \(6\) edge-disjoint open paths
of length at most \(n\) between the successive partial sums, starting
at \(0\). Counting the tuples and applying disjoint occurrence and
translation invariance gives
\[
 \left(\frac n{12}\right)^5\bigl(\mu_{4n}(x)-\mu_n(x)\bigr)
 \le \sum_{\mathbf y}\PP_{\pc}(E_{\mathbf y})
 \le \sum_{\mathbf y}\prod_{i=1}^6\mu_n(y_i)
 =\mu_n^{*6}(x).
\]
Only tuples with \(\supnorm{y_i}\le n\) for every \(i\) can contribute.
\end{proof}

\paragraph{The two bounds for the iteration.}
For \(r\ge1\) an integer, put
\[
 s:=d-2,\qquad w_r(y):=1+\left(\frac{\supnorm{y}}r\right)^2,\qquad
 \Delta_r(x):=\mu_{4r^2}(x)-\mu_{r^2}(x).
\]
Recall that \(\mu_{r^2}\le2\tau_{p_r}\) by thinning.
Lemma~\ref{lem:distance} gives the weighted mass bound below.
For the increment, Lemmas~\ref{lem:cuts} and~\ref{lem:distance} give
\[
 0\le \Delta_r(x)\le 12^5 r^{-10}\mu_{r^2}^{*6}(x)
 \le 12^5 r^{-10}\cdot2^6\tau_{p_r}^{*6}(x)
 \le C r^{-10}r^{12-d}=C r^{-s}.
\]
We may thus fix \(C\ge1\) so that for every such \(r\),
\begin{equation}\label{eq:two}
 \sum_y w_r(y)\mu_{r^2}(y)\le C r^2,\qquad
 0\le\Delta_r(x)\le C r^{-s}\quad\text{for all }x .
\end{equation}

\subsection{The contribution of short connections}\label{sec:decay}

We keep \(s=d-2\), \(w_r(y)=1+(\supnorm{y}/r)^2\) and the same constant
\(C\) in \eqref{eq:two}. The increment bound is summable over
dyadic \(r\ge\supnorm{x}\). For \(r\ll\supnorm{x}\), we need the extra
decay in \(\supnorm{x}\) supplied by the next lemma. The key is to put
a large power \(K\) of the distance on a single piece of the path.

\begin{lemma}\label{lem:far}
There exist an integer \(K>s\) and a constant \(B\ge1\) such that
for every \(r=2^m\), \(m=0,1,\ldots\), and every \(x\in\Z^d\),
\begin{equation}\label{eq:ind}
 \supnorm{x}^K\mu_{r^2}(x)\le B r^{K-s}.
\end{equation}
\end{lemma}

\begin{proof}
Choose \(K>s\) large enough that
\begin{equation}\label{eq:choice}
 1+6\cdot 12^5 C^5(4/3)^K\le 2^{K-s}.
\end{equation}
This is possible since \(4/3<2\). Put \(D:=20\cdot6^K\) and
\(B:=\max\{1,D^K C\}\).
At \(r=1\), \(\mu_1(x)\le1\) and \(\mu_1(x)=0\) if \(\supnorm{x}>1\).
Suppose \eqref{eq:ind} holds at \(r\). To go to \(2r\), we must add
\(\supnorm{x}^K\Delta_r(x)\) to the left side of \eqref{eq:ind}.

If \(\supnorm{x}\le Dr\), then
\[
 \supnorm{x}^K\Delta_r(x)\le (Dr)^K C r^{-s}\le B r^{K-s}
\]
by \eqref{eq:two}. This suffices since \(2^{K-s}\ge2\).

If \(\supnorm{x}> Dr\), consider any \(y_1+\cdots+y_6=x\).
Choose \(i\) maximizing \(\supnorm{y_i}\). We claim that
\begin{equation}\label{eq:weightgain}
 \supnorm{x}^K\le(4/3)^K \supnorm{y_i}^K\prod_{j\ne i}w_r(y_j).
\end{equation}
Indeed, if \(\supnorm{y_i}\ge\frac34\supnorm{x}\), each weight is at least \(1\).
Otherwise the other \(5\) displacements have total norm greater than
\(\supnorm{x}/4\). Some \(j\ne i\) has
\(\supnorm{y_j}>\supnorm{x}/20>6^K r\), so \(w_r(y_j)\ge6^K\).
Hence \(\supnorm{y_i}^K w_r(y_j)\ge(\supnorm{x}/6)^K 6^K=\supnorm{x}^K\).

For each of the \(6\) possible indices \(i\), the other \(5\)
displacements determine \(y_i\). Use the induction hypothesis at
\(y_i\) and sum freely over the other displacements. Equations
\eqref{eq:fivecuts} and \eqref{eq:weightgain} give
\begin{align*}
 \supnorm{x}^K\Delta_r(x)
 &\le 12^5 r^{-10}\supnorm{x}^K \mu_{r^2}^{*6}(x)\\
 &\le 12^5 r^{-10}\,6(4/3)^K B r^{K-s}
            \bigg(\sum_y w_r(y)\mu_{r^2}(y)\bigg)^5\\
 &\le 6\cdot12^5 C^5(4/3)^K B r^{K-s}.
\end{align*}
Adding the term at scale \(r\) and using \eqref{eq:choice} yields
\[
 \supnorm{x}^K\mu_{4r^2}(x)
 \le \bigl(1+6\cdot12^5 C^5(4/3)^K\bigr) B r^{K-s}
 \le B(2r)^{K-s}.\qedhere
\]
\end{proof}

\begin{proposition}\label{prop:upper}
For \(7\le d\le10\),
\[
 \sup_{x\in\Z^d}\max\{1,\supnorm{x}\}^{d-2}\tau_{\pc}(x)<\infty .
\]
\end{proposition}
\begin{proof}
For \(x\ne0\), take \(r\) dyadic with \(r\le\supnorm{x}<2r\).
Since every connection has finite length, Lemma~\ref{lem:far}
and \eqref{eq:two} give
\[
 \tau_{\pc}(x)=\mu_{r^2}(x)+\sum_{j\ge0}\Delta_{2^j r}(x)
 \le B r^{-s}+C\sum_{j\ge0}(2^j r)^{-s}
 \le (B+2C)2^s\supnorm{x}^{-s}.
\]
At \(x=0\) the two-point function equals \(1\).
\end{proof}

\section{A lower bound by removing convolution factors}\label{sec:finish}

We first smooth the two-point function enough to obtain a lower bound
by Fourier inversion. Raising the parameter slightly allows us to remove
one smoothing factor at a time using Lemma~\ref{lem:glue}.

Proposition~\ref{prop:upper} gives \(W(x)\tau_{\pc}(x)\le C\), where
\(W(x):=(1+\supnorm{x})^{d-2}\). Fix a large constant \(L\ge1\).
We consider \(x\in\Z^d\) and integers \(r\) satisfying
\begin{equation}\label{eq:scales}
 r\ge L,\qquad L\supnorm{x}\le r\le(L+1)(1+\supnorm{x}).
\end{equation}
For \(1\le j\le7\) put
\[
 b_j:=\pc-j/r^2,\qquad
 T_j:=\tau_{b_j},\qquad
 H_j(x,r):=\frac{W(x)T_j^{*j}(x)}{r^{2(j-1)}}.
\]
Choose \(L\) so that \(7/L^2\le\pc-\pb\), hence \(b_j\ge\pb\).
By \eqref{eq:susc}, \(cr^2\le\chi_{b_j}\le Cr^2\) for all \(7\) parameters.
Each step from \(H_{j+1}\) to \(H_j\) will remove a factor of the
convolution at the cost of raising the parameter by \(r^{-2}\).

\begin{lemma}\label{lem:start}
For \(L\) sufficiently large, \(\inf_{x,r} H_7(x,r)>0\), with
the infimum over \eqref{eq:scales}.
\end{lemma}

\begin{proof}
Write \(T:=T_7\), \(X:=X_{b_7}\).
As in Section~\ref{sec:comparison}, the Fourier integral is normalized to total mass \(1\).
On \(\supnorm{k}\le\pi/r\) we have \(\sigma(k)\le\pi^2/(2r^2)\), so
\eqref{eq:box} gives \(1/X(k)\le\chi_{b_7}^{-1}+2\sigma(k)\le C/r^2\).
The cube has mass \(r^{-d}\). Positivity and Fourier inversion give
\[
 T^{*7}(0)=\int X(k)^7\ge r^{-d}(c r^2)^7\ge c' r^{14-d}.
\]
On the other hand, Lemma~\ref{lem:grid} gives
\(T^{*6}(0)\le C\chi_{b_7}^{6-d/2}\le Cr^{12-d}\).
The inequalities \(|\sin(s+t)|\le|\sin s|+|\sin t|\) and
\(|\sin(nt)|\le |n|\,|\sin t|\) for \(n\in\Z\), followed by
Cauchy--Schwarz, give
\[
 1-\cos(k\cdot x)\le d\sum_i x_i^2(1-\cos k_i)
              \le d^2\supnorm{x}^2\sigma(k).
\]
Thus \eqref{eq:ir} gives
\[
 T^{*7}(0)-T^{*7}(x)=\int X(k)^7(1-\cos(k\cdot x))
 \le 2d^2\supnorm{x}^2 T^{*6}(0)\le C L^{-2}r^{14-d}.
\]
The constants so far are independent of \(L\). Choose \(L\) so
that this last bound is at most half the lower bound at \(0\).
Since \(W(x)\ge (r/(L+1))^{d-2}\), the assertion follows.
\end{proof}

\begin{lemma}[Removing a factor]\label{lem:step}
Fix this \(L\). For \(1\le j\le6\), a uniform positive lower
bound for \(H_{j+1}\) implies one for \(H_j\) on \eqref{eq:scales}.
\end{lemma}

\paragraph{A uniform estimate for the long arm.}
For \(\pb\le q<\pc\) let \(T,V,g\) be as in Lemma~\ref{lem:glue}.
Given \(\varepsilon>0\), we may choose \(R\) such that
\begin{equation}\label{eq:long}
 \sup_x(V*T^{*2})(x)\le\varepsilon
\end{equation}
uniformly in \(q\). Recall \(T:=\tau_q\) and
\(V(z):=T(z)\mathbf1_{\{\supnorm{z}>R\}}\).
The Fourier transform \(X:=X_q\) is positive and
\(\widehat V(k):=\sum_z V(z)e^{\mathrm i k\cdot z}\) is real by symmetry.
Fourier inversion and Cauchy--Schwarz give
\begin{align*}
 (V*T^{*2})(x)^2
 &=\left(\int\widehat V(k) X(k)^2\cos(k\cdot x)\right)^2\\
 &\le\left(\int\widehat V(k)^2 X(k)\right)\left(\int X(k)^3\right)\\
 &=(V^{*2}*T)(0)\,T^{*3}(0)\\
 &\le (V*T^{*2})(0)\,\tau_{\pc}^{*3}(0).
\end{align*}
Now use \eqref{eq:g} on the first factor and \eqref{eq:triangle} on
the second. Note that \eqref{eq:long} at \(x=0\) gives
\(\sum_y g(y)\le\varepsilon\).

\begin{proof}[Proof of Lemma~\ref{lem:step}]
Recall \(W(x):=(1+\supnorm{x})^{d-2}\) from Section~\ref{sec:finish}.
Proposition~\ref{prop:upper} gives \(WT\le C\) pointwise. For every integer \(m\ge1\),
\[
 W(x)T^{*m}(x)\le C_m\chi_q^{m-1}.
\]
To see this, in each tuple \(z_1+\cdots+z_m=x\) some
\(\supnorm{z_i}\ge\supnorm{x}/m\), so \(W(x)\le m^{d-2}\sum_i W(z_i)\).
Use \(W(z_i)T(z_i)\le C\) and sum over the other \(m-1\)
displacements to get the bound with \(C_m:=Cm^{d-1}\).

To bound the error, use \(W(x)\le 2^{d-2}(W(y)+W(x-y))\)
and \(Wg\le C(T*V)\), which follows from \(g=T(T*V)\).
Thus for \(j\ge1\),
\begin{align*}
 W(x)(g*T^{*(j+1)})(x)
 &\le C\big((Wg)*T^{*(j+1)}\big)(x)
       + C'_j\chi_q^j\sum_y g(y)\\
 &\le C\big((V*T^{*2})*T^{*j}\big)(x)+ C'_j\chi_q^j\varepsilon\\
 &\le C''_j\varepsilon\,\chi_q^j
\end{align*}
by \eqref{eq:long}. These constants are independent of \(R\)
and \(\varepsilon\).

Now take \(p:=b_{j+1}=\pc-(j+1)/r^2\) and
\(q:=b_j=\pc-j/r^2\), so \(q-p=r^{-2}\). Convolve \eqref{eq:glue}
with \(\tau_p^{*(j-1)}\), using the unit mass \(\delta_0\) if \(j=1\).
Bound the added factors on the right by \(T=\tau_q\). We obtain
\[
 \tau_p^{*(j+1)}(x)\le 3B_R r^2\,\tau_q^{*j}(x)+(g*T^{*(j+1)})(x).
\]
Since \(\chi_q\le Cr^2\), multiplying by \(W(x)/r^{2j}\) gives
\[
 H_{j+1}(x,r)\le 3B_R H_j(x,r)+D_j\varepsilon .
\]
If \(H_{j+1}\ge c_j>0\), take \(\varepsilon\) so that
\(D_j\varepsilon\le c_j/2\), then fix the corresponding \(R\).
We obtain \(H_j\ge c_j/(6B_R)>0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
In dimensions \(7\le d\le10\), start with Lemma~\ref{lem:start}
and apply Lemma~\ref{lem:step} for \(j=6,5,\ldots,1\).
For any \(x\) take \(r:=\lceil L(1+\supnorm{x})\rceil\).
This choice satisfies \eqref{eq:scales}. We obtain
\[
 0<c\le H_1(x,r)=W(x)\tau_{\pc-1/r^2}(x)
     \le W(x)\tau_{\pc}(x)\le C,
\]
where the last inequality is Proposition~\ref{prop:upper}.
This proves \eqref{eq:mf}.
\end{proof}

\section{Near-critical increments}\label{sec:increments}

Here \(d>6\) is arbitrary. We use \eqref{eq:mf} and the two-cluster
inequality \eqref{eq:diffglue}, whose proof holds in every dimension.
Throughout this section write
\[
 U=\tau_{\pc},\qquad H=U*U,\qquad r=R_x .
\]
The convolution bound
\begin{equation}\label{eq:bubble}
                    H(x)\le C r^{4-d}
\end{equation}
follows by summing first within distance \(r/3\) of either endpoint.
There one factor is at most \(Cr^{2-d}\) and the other has sum at most
\(Cr^2\). The rest of the box of radius \(2r\) contributes at most
\(Cr^d r^{4-2d}\). The dyadic annuli beyond the box contribute at most
\(C\sum_{j\ge1}(2^jr)^{4-d}\).

\begin{proof}[Proof of Theorem~\ref{th:increments}]
On \(0\conn x\) let \(D_x\) be the length of a shortest open path at
\(\pc\). Each of its vertices \(z\) witnesses
\((0\conn z)\disj(z\conn x)\). Hence by BK and \eqref{eq:bubble},
\[
 \E_{\pc}[D_x\mid 0\conn x]\le\frac{H(x)}{U(x)}\le Cr^2 .
\]
Choose the path before thinning to \(p\). Jensen's inequality applied to
its survival probability gives, for \(\pc/2\le p\le\pc\),
\begin{equation}\label{eq:jensen}
 \frac{\tau_p(x)}{U(x)}
 \ge \E_{\pc}\big[(p/\pc)^{D_x}\mid 0\conn x\big]
 \ge \exp\big[-C(\pc-p)r^2\big].
\end{equation}
Here \(\log(p/\pc)\ge -2(\pc-p)/\pc\). This proves the first bound
of \eqref{eq:window}. If \((\pc-p)r^2\le M\), sum over \(\|z\|_\infty\le r\).
Both \(R_z\) and \(R_{x-z}\) are at most \(2r\), so applying
\eqref{eq:jensen} to each factor yields
\begin{equation}\label{eq:bubblelower}
             \tau_p^{*2}(x)\ge c_{d,M}r^{4-d}.
\end{equation}

For the upper bound on the increment, \eqref{eq:russo} and monotonicity give
\[
   \tau_q(x)-\tau_p(x)
       \le (q-p)\sum_{\|e\|_1=1}H(x-e)
       \le C(q-p)r^{4-d}.
\]
For the lower bound let \(V_L(z)=U(z)\mathbf1_{\{\|z\|_\infty>L\}}\),
\(G_L(z)=U(z)(U*V_L)(z)\), and \(B_L=(2L+1)^d\).
Use \eqref{eq:diffglue} and enlarge the nonnegative error terms to
criticality, keeping the difference quotient unchanged. This gives
\begin{equation}\label{eq:useincrement}
 \tau_p^{*2}(x)\le B_L U(x)+
  2B_L\frac{\tau_q(x)-\tau_p(x)}{q-p}+(G_L*H)(x).
\end{equation}

The size of the error relative to \eqref{eq:bubblelower} is the reason
for the restriction \(d>6\). Indeed,
\(0\le G_L(z)\le U(z)H(z)\le C R_z^{6-2d}\), a summable bound.
For each \(z\), \(G_L(z)\to0\) as \(L\to\infty\) by \eqref{eq:bubble}.
Thus \(\|G_L\|_1\to0\). Where \(R_{x-z}\ge r/2\), the convolution
in \eqref{eq:useincrement} is bounded by \(Cr^{4-d}\|G_L\|_1\).
On the complement \(R_z\ge r/2\), so the contribution is at most
\[
    Cr^{6-2d}\sum_{R_y<r/2}H(y)
                  \le Cr^{10-2d}=o(r^{4-d}).
\]
Choose \(L\) large depending on \(d,M\), then \(r\) large with \(L\)
fixed. Since \(B_LU(x)\le C B_Lr^{2-d}\), the first and last terms
on the right of \eqref{eq:useincrement} sum to at most half the lower
bound in \eqref{eq:bubblelower}. This proves the lower bound for large \(r\).

For each of the finitely many remaining \(x\ne0\) fix a simple path from
\(0\) to \(x\). In the uniform coupling, require its first edge to have
label in \((p,q]\), its other edges to have labels below \(\pc/2\), and
all other edges incident to \(0\) to have labels above \(\pc\). This event
has probability \(c_x(q-p)\) with \(c_x>0\), and gives connection at \(q\)
but not at \(p\). Here \(0<\pc<1\), also immediate from \eqref{eq:mf}.

Finally let \(a=\pc/2\) and \(p'=\max\{p,\pc-a/r^2\}\). For \(p<\pc\)
apply \eqref{eq:window} to \(p'\) and \(q=\pc\). Dividing by \(U(x)\)
and using monotonicity gives the lower bound in \eqref{eq:deficit},
since \(\min\{a,(\pc-p)r^2\}\asymp_d\min\{1,(\pc-p)r^2\}\).
The same estimate gives the upper bound when \(p'=p\). Otherwise
\((\pc-p)r^2>a\) and the left side is at most one. At \(p=\pc\)
both sides vanish.
\end{proof}

\section{Proof of the reciprocal estimate}\label{sec:fourierproof}

Return to \(7\le d\le10\). In this section and the appendices we use only
subcritical percolation, independently of the spatial deductions above.
We describe the expansion and show how three tests of the convolution
inverse prove Theorem~\ref{thm:A}. The longer estimates for these tests are proved
in Appendices~\ref{sec:local}--\ref{sec:certificate}.

\subsection{The inverse and the comparison function}

Put \(\pb=1/(D-1)\). From every nonempty self-avoiding path at least one
of the \((D-1)^3\) non-backtracking three-step continuations closes a
square with its last edge. For some \(p>\pb\) we therefore have
\(p^3((D-1)^3-1)<1\). Counting paths in blocks of three gives a finite
expected number of open self-avoiding paths from the origin at this \(p\).
Thus \(\pb<\pc\).

At fixed \(p<\pc\) omit the subscript \(p\) from \(X,\chi,\tau\), and put
\(q=1-p\). For a finite box \(\Lambda\), sum
\(\big|\sum_{x\in H\cap\Lambda}e^{\mathrm i k\cdot x}\big|^2\)
over all open clusters \(H\) meeting \(\Lambda\).
Each isolated vertex in \(\Lambda\) contributes one. Taking expectations
and dividing by \(|\Lambda|\) gives
\[
 \frac{1}{|\Lambda|}\sum_{x,y\in\Lambda}
     \tau(y-x)e^{\mathrm i k\cdot(y-x)}\ge q^D .
\]
Letting the boxes grow, summability gives \(X(k)\ge q^D\) for all \(k\).
Subcritical exponential decay makes \(X\) smooth, so \(1/X\) is smooth
as well. Repeated integration by parts gives
\[
  Q=(1/X)^\vee,\qquad Q*\tau=\delta,\qquad
  \sum_x(1+|x|)^m|Q(x)|<\infty\quad (m\ge0).
\]
We write \(Qf=Q*f\) for a bounded function \(f\).

For \(d=7,8,9,10\), respectively, take
\[
   \pu=.0797,\quad .0692,\quad .0605,\quad .054 .
\]
Define
\begin{equation}\label{eq:profiles}
 \begin{gathered}
 R(u)=u^{38}\big[1+38(1-u)+741(1-u)^2\big],\\
 P(v)=\begin{cases}
  1/1.037+(1.1-1/1.037)R((1+v)/2)& d=7,\\
  1.19 &8\le d\le10
 \end{cases}.
 \end{gathered}
\end{equation}
For \(k\ne0\) let \(Y(k)=P(\la(k))/\sig(k)\).
Terminating decimals denote exact rational numbers. The polynomial
\(R(u)\) is the probability of at most two failures in forty independent
trials with success probability \(u\). Thus \(P\) is nondecreasing on
\([-1,1]\) and \(1/1.037\le P\le1.19\).
The flatness \(P'(1)=P''(1)=0\) will allow us to sum the tails of three
walk series in dimension seven.

For the estimates it suffices to consider
\begin{equation}\label{eq:regime}
        \pb\le p\le\pu,\qquad p<\pc .
\end{equation}
Thus \(p\le .08\) and \(Dp\le1.12\). We use the shorthand \(X\le Y\)
for all nonzero frequencies. The initial test will use only
\(p=\pb\). This distinction matters since a pointwise spatial bound
at \(\pb\) does not imply the corresponding Fourier inequality.

\subsection{Restoring deleted vertices}\label{sec:restore}
Write \(\CC_i^{-S}\) for the open cluster of \(i\) after deleting a finite
set \(S\) of vertices, \(\tau^{-S}(i,j)\) for the corresponding connection
probability, and \(\CC_i\) for the full cluster. A connection probability
vanishes if either endpoint was deleted. We abbreviate \(-\{i\}\) by \(-i\).

The point of restoring \(S\) is to compare the sum of \(Qf\) over
\(\CC_i^{-S}\) with the sum over \(\CC_i\), whose expectation is exactly
\(f(i)\). The new vertices come in disjoint clusters. We count each added
cluster once, even if several vertices of \(S\) could have led to it.

A state is a pair $(i,S)$ consisting of a finite deleted set $S$ and a
starting vertex $i\notin S$. To perform one restoration from this state
take an independent percolation sample and proceed as follows.
\begin{enumerate}
\item Determine $H_0:=\CC_i^{-S}$. Mark $u\in S$ if it has an open edge to
$H_0$. Conditional on $H_0$ the marks are independent with probabilities
$1-q^{n_u(H_0)}$, where $n_u(A)$ counts the neighbors of $u$ in $A$.
The edges internal to $H_0^c$ are independent of these marks and have their
original product law.
\item Start with $A=H_0$ and process $S$ in an independent uniform order.
When a marked $u$ is reached and $u\notin A$, record $(u,A)$, determine
the increment $\CC_u^{-A}$ and add it to $A$.
\end{enumerate}
Let $Kg(i,S)$ be the expected sum of $g$ over the records. Let $K^\circ$
be the version in which $0$ comes first if $0\in S$, with the remaining
order still uniform. At each record the edges internal to $A^c$ have their
original independent law, since all previously queried edges are incident
to $A$. The increments are exactly the distinct clusters in $H_0^c$ containing
a mark. The final set is $\CC_i$. Every record satisfies
\begin{equation}\label{eq:record}
                 u\in S,\qquad i\conn u,\qquad i\in A\subseteq\CC_i^{-u}.
\end{equation}
Indeed, just before adding $u$ the set $A$ is connected and avoids $u$.

Define an initial measure $\mu$ by starting with $H_0=\{0\}$, processing
$\nn$ in an independent uniform order and marking the endpoints of open
root edges. Again take the expected counting measure of the records.
The final set has the law of $\CC_0$. Write $\eta$ for the mass of records
at any given neighbor $e$ under $\mu$. It is independent of $e$.

Each record adds at least one vertex. In particular the number of records
is bounded by the size of the final cluster. For a bounded function $f$ put
\[
 e_f(i,S):=f(i),\quad b_f(i,S):=(q^{-n_i(S)}-1)f(i),\quad
 F_f(i,S):=\sum_z\tau^{-S}(i,z)(Q f)(z).
\]
These functions are uniformly bounded at fixed subcritical $p$.
For $f=\delta_y$, the point mass at $y$, shorten the subscript to $y$.
The conditional expectation of the sum of $Qf$ on an increment given the
history at its record is the corresponding $F_f$. On the complete cluster
the expected sum is $\tau*Q*f=f$. Thus
\begin{equation}\label{eq:FF}
              F_f=e_f-KF_f=e_f-K^\circ F_f,\qquad
              (Qf)(0)=f(0)-\mu F_f .
\end{equation}

In particular, if \(f(0)=0\) and \(f\) is constant on the neighbors of
\(0\), two applications of these identities give
\begin{equation}\label{eq:twosteps}
             -(Qf)(0)=D\eta f(e)-\mu K F_f,
\end{equation}
where \(e\) is any unit lattice vector. The leading term only sees a
nearest neighbor. In Appendix~\ref{sec:modify} we remove the possible
record at the last position of the initial order. This changes the leading
coefficient slightly and gives a nonnegative measure for the remainder.
The cancellation at this step is useful for the second moment bounds.

\subsection{The tests and the cancellation}
Write \(t=\tau(e)\), \(T=\tau^{*3}\) and let \(\cG\) be the group of
signed coordinate permutations. For \(k\ne0\), put \(s=\sigma(k)\) and
\begin{equation}\label{eq:w}
 w(x)=\E_{g'\in\cG}[1-\cos(k\cdot g'x)],\qquad
 D_{\off}(k)=\sum_{|x|_1\ge2} w(x)\tau(x)^2 .
\end{equation}
Here the group element is uniform. We have \(w(e)=s\) and
\(0\le w(x)\le\min(2,s|x|^2)\). Indeed, averaging over the signs gives
a product of cosines. Apply \(1-\prod_i b_i\le\sum_i(1-b_i)\) for
\(b_i\in[-1,1]\), use \(1-\cos(nt)\le n^2(1-\cos t)\) for integers
\(n\), and average over permutations. Symmetry gives
\[
        I_p(k):=\frac1{X_p(k)}-\frac1{\chi_p}=-(Qw)(0).
\]
The following proposition collects the bounds needed from the expansion.
Its proof ends in Appendix~\ref{sec:certificate}.

\begin{prop}[Estimates on the inverse]\label{pr:tests}
Assume \eqref{eq:regime}. If \(p=\pb\) or \(X\le Y\), then
\begin{equation}\label{eq:posmom}
       \sum_{x\ne0}|x|^2[-Q(x)-1.13J(x)]_+\le .275 .
\end{equation}
There are \(\gamma>0\), \(c_*\ge0\) and a function \(\mathcal E\) on \((0,2]\)
such that, for every \(k\ne0\), the two functions
\(f=w\) and \(f=w(1-c_*T/3)\) satisfy
\begin{equation}\label{eq:testform}
   -(Qf)(0)\ge\gamma f(e)-c_*D_{\off}(k)+s \mathcal E(s)
\end{equation}
and
\begin{equation}\label{eq:strict}
 \gamma+\mathcal E(s)+c_*\max\left\{Dt^2-\frac{\gamma T(e)}{3},
                        -\frac{D_{\off}(k)}s\right\}
        \ge\frac{1}{P(1-s)}.
\end{equation}
Finally, at \(p=\pu\) under \(X\le Y\), the test \(f=1-\tau\) gives
\begin{equation}\label{eq:exclusion}
                   -(Qf)(0)>1 .
\end{equation}
\end{prop}

For the two frequency tests the same error \(c_*D_{\off}\) occurs.
The use of the second test is that it cancels precisely this term.

Write $D_w(k):=\sum_y w(y)\tau(y)^2=D_{\off}(k)+Dt^2s$.
For $x=X(\ell),\ y'=X(\ell+k)$ we have
\begin{align}
   \calR_4(k)&=\tfrac12\int\frac{(x-y')^4}{xy'}\,d\ell\notag\\
             &=-\sum_y Q(y)T(y)w(y)-3D_w(k).\label{eq:four}
\end{align}
By Parseval and orbit symmetry, $D_w(k)=\tfrac12\int(x-y')^2\,d\ell$,
while the negative of the weighted sum of $QT$ is
$\tfrac12\int(x^3-y'^3)(1/y'-1/x)\,d\ell$. Apply
\[
       (x^3-y'^3)(1/y'-1/x)=3(x-y')^2+(x-y')^4/(xy')
\]

to obtain \eqref{eq:four}. Thus for \(f=w(1-c_*T/3)\),
\[
   -(Qf)(0)=I_p(k)-c_*D_w(k)-c_*\calR_4(k)/3 .
\]
Apply \eqref{eq:testform} first to this \(f\), then to \(w\).
The first choice cancels \(D_{\off}\) and the second gives a useful
alternative at larger frequencies. Together they give
\begin{equation}\label{eq:gap}
 \frac{I_p(k)}s\ge
 \gamma+\mathcal E(s)+c_*\max\left\{Dt^2-\frac{\gamma T(e)-\calR_4(k)/s}{3},
                                -\frac{D_{\off}(k)}s\right\}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By \eqref{eq:strict} and \(\calR_4\ge0\), whenever \(p=\pb\) or \(X\le Y\)
in \eqref{eq:regime},
\begin{equation}\label{eq:improvement}
       \frac{1}{X_p(k)}=\frac1{\chi_p}+I_p(k)
          \ge\frac1{\chi_p}+\frac{\sigma(k)}{P(\la(k))}
          >\frac{1}{Y(k)}\qquad(k\ne0).
\end{equation}
For the opposite inequality, discard the negative terms in
\(\sum_x[-Q(x)-1.13J(x)]w(x)\). Since \(\sum_x J(x)w(x)=s\),
\eqref{eq:posmom} and \(w(x)\le s|x|^2\) give
\begin{equation}\label{eq:otherdirection}
                  I_p(k)\le(1.13+.275)\sigma(k)<2\sigma(k)
                       \qquad (k\ne0).
\end{equation}

The function \(p\mapsto\max_{k\in\T^d}\sigma(k)X_p(k)/P(\la(k))\)
is continuous on compact subcritical intervals. Indeed,
\eqref{eq:russo} summed over the lattice gives continuity of \(\tau_p\)
in \(\ell^1\), hence uniform continuity of its transform in the
parameter on such intervals. The maximum is strictly below one at
\(\pb\) by \eqref{eq:improvement}. At a first contact with one, the
hypothesis \(X\le Y\) would hold and \eqref{eq:improvement} would make
the ratio strictly smaller than one at every nonzero frequency.
At zero it vanishes. Compactness rules out such a contact.

If \(\pu<\pc\), we could now apply \eqref{eq:exclusion} at \(\pu\).
But for \(f=1-\tau\) we have \(-(Qf)(0)=1-\chi^{-1}<1\).
Thus \(\pc\le\pu\). For all \(\pb\le p<\pc\), \eqref{eq:improvement}
and \eqref{eq:otherdirection} prove \eqref{eq:box} since \(P\le1.19\).
At zero both sides and the reciprocal difference are zero.
\end{proof}

In the appendices we prove Proposition~\ref{pr:tests}.
Appendix~\ref{sec:local} treats deletion at the root.
Appendix~\ref{sec:modify} extracts the main term of the expansion.
Appendix~\ref{sec:pair} bounds its remainder by summing chains of
restorations. Appendix~\ref{sec:gap} reduces the three tests to explicit
inequalities. The last two appendices check these inequalities, first
in dimensions eight through ten, then in dimension seven.

\clearpage
\appendix
\section{Percolation at a deleted root}\label{sec:local}

We work throughout the appendices under \eqref{eq:regime}. The aim is
to prove Proposition~\ref{pr:tests} using the restoration procedure in
Section~\ref{sec:restore}. Write \(\tau,\chi,X,Q,q\) as in
Section~\ref{sec:fourierproof}. We use the Euclidean norm \(|\cdot|\)
in all moment estimates. The following kernels are invariant under
signed coordinate permutations,
\begin{equation}\label{eq:dict}
 \begin{gathered}
 t:=\tau(e),\quad u:=t-p,\quad r:=\tau-\delta,\quad v:=\sum_z\tau(z)^2,\\
 B:=\tau*\tau,\quad T:=\tau*\tau*\tau,\quad
 H:=\tau*r,\quad F:=r*r,\quad M:=B*r,\\
 C(z):=\sum_x|x-z/2|^2\tau(x)\tau(x-z).
 \end{gathered}
\end{equation}
where $e$ is any unit lattice vector. Here $r$ is a kernel, the
two-point function with the origin removed. In particular $H=B-\tau$,
$F=B-2\tau+\delta$ and $M=T-B$.
The centering at $z/2$ in $C(z)$ will eliminate cross terms when we
square the displacement of a chain of restorations.

\subsection{Connections through edges at the root}

For $i\in\nn$ put
\begin{equation}\label{eq:arms}
 \begin{gathered}
 U_i(y):=p\tau^{-0}(i,y),\quad U:=\sum_{i\in\nn}U_i,\quad E:=U-r,\\
 L(x,y):=U(x)U(y)-\suma U_i(x)U_i(y),\quad L(x):=L(x,x).
 \end{gathered}
\end{equation}
For fixed $y\ne0$, let $m$ count the neighbors of $0$ in the cluster of $y$
after deletion of $0$. Put
\[
                  a_j:=1-q^j,\qquad e_j:=pj-a_j .
\]
Conditional on the cluster partition with the root removed, the edges at
the root open independently. The probability of joining the cluster of $y$
is $a_m$. Therefore
\begin{equation}\label{eq:rootm}
           \tau(y)=\E[a_m],\quad U(y)=p\E[m],\quad E(y)=\E[e_m].
\end{equation}

\begin{lem}\label{le:arms}
With $h_p:=Dp/(1-q^D)$ we have
\begin{align}
 r\le U&\le\min\big\{ h_p r,\, DpJ*\tau,\,
                 [DpJ*\tau-(2p+(D-2)p^2)\tau]/q^2\big\},\label{eq:u}\\
 0\le E&\le (L*\tau)/2,\qquad U_i(y)\ge p[\tau(y-i)-t\tau(y)],\label{eq:E}\\
 L(y)&\le\min\big\{(1-1/D)U(y)^2,\, U(y)^2-p^2\1_{\nn}(y)\big\}.\label{eq:lcap}
\end{align}
The last bound in \eqref{eq:u} is used only at $y\ne0$.
\end{lem}
\begin{proof}
Since $a_j/j$ is nonincreasing for $j\ge1$, we have $a_m\le pm\le h_p a_m$.
Dropping the deletion gives the second upper bound. The excess $e_m$ is at
most the conditional mean number of unordered pairs of open root edges
to the given cluster. For fixed distinct first edges their neighbors and
$y$ must be connected in the graph with $0$ deleted. Use BK at a branch
point $b$, keeping the deletion on the first two arms and allowing the
third to use the whole graph. This gives
\[
      E(y)\le\frac12\sum_b\sum_{\substack{i,j\in\nn\\i\ne j}}
                           U_i(b)U_j(b)\tau(y-b).
\]
If removing the root destroys a connection from $i$ to $y$, a simple path
splits at the root into two edge-disjoint open paths. This proves the lower
bound on $U_i$, also at $y=0$. Cauchy--Schwarz and $U_e(e)=p$ give
\eqref{eq:lcap}. We prove the remaining part of \eqref{eq:u} next.
\end{proof}

\begin{lem}[Spatial recursion]\label{le:local}
Let $0\le u_l\le t-p$. One can always take $\Delta=0$. When $1-3p-Du_l\ge0$
one may also take any
\begin{equation}\label{eq:delta}
 0\le\Delta\le Dp u_l+q(1-3p-Du_l)
       (D-2)\left(1-\frac{(D-2)p}3\right)\frac{p^3}{1+p^2}.
\end{equation}
Then
\begin{equation}\label{eq:basic}
        \tau\le (1-zt)\delta+zJ*\tau,\qquad
                         z:=\frac{Dp}{1+(D-1)p^2+\Delta}.
\end{equation}
At $p=\pb$ the choice $\Delta=0$ gives
\begin{equation}\label{eq:base}
             \tau_{\pb}\le\frac{D-2}{D-1}\sum_{n\ge0}J^{*n}.
\end{equation}
\end{lem}
\begin{proof}
For each cluster $A$ of the graph with $0$ deleted let $m_A:=|A\cap\nn|$.
Put
\[
        f_j:=j(a_j-p),\qquad
        K_0:=\sum_A f_{m_A}=\suma(a_{m_{\CC_i^{-0}}}-p).
\]
The variable $K_0$ is increasing in the open edges of the deleted graph
and $\E[K_0]=D(t-p)$. Given that graph, the neighbors in the cluster of $y$
are connected to $y$ already. For each other neighbor both clusters must
join the root. Hence
\[
       D(J*\tau)(y)=\E[m+a_m((D-m)p+K_0-f_m)].
\]
It follows for $y\ne0$ that
\begin{align}
 V(y)&:=Dp(J*\tau)(y)-(1+(D-1)p^2)\tau(y)\notag\\
     &=\E[e_m-p^2(m-1)a_m+p a_m(K_0-f_m)].\label{eq:rootV}
\end{align}
For $j\ge1$, concavity gives the inequality in
\[
 e_j=p\sum_{i<j}a_i\ge jp a_{j-1}/2,\quad
 f_j=jq a_{j-1},\quad (j-1)a_j=f_j+e_j .
\]
Thus $p^2 f_j\le2pq e_j$ and $e_j-p^2(j-1)a_j\ge q^2e_j$, also for $j=0$.
Since $K_0-f_m\ge0$, we have $V(y)\ge q^2 E(y)$. This gives the final
bound in \eqref{eq:u} and the case $\Delta=0$.

To allow a positive $\Delta$, use $a_m\ge p\1_{\{m>0\}}$ and positive
association of $\{m>0\}$ with $K_0$ to obtain
\begin{align*}
 p\E[a_m(K_0-f_m)]
 &\ge p^2[D(t-p)\Pp(m>0)-\E[f_m]]\\
 &\ge Dp u_l\tau(y)-(Dq u_l+2pq)E(y).
\end{align*}
In the second line first replace $t-p$ by $u_l$, then use
$a_m\le p\1_{\{m>0\}}+(q/p)e_m$, which follows for $m\ge1$ from
$e_m\ge p a_{m-1}$. This avoids any monotonicity assumption on $K_0-f_m$
after subtraction of the target cluster. We have proved
\begin{equation}\label{eq:gain}
        V(y)\ge Dp u_l\tau(y)+q(1-3p-Du_l)E(y).
\end{equation}

Finally the first three terms of inclusion-exclusion give
\[
  e_m\ge\binom m2p^2-\binom m3p^3
          \ge \left(1-\frac{(D-2)p}3\right)\binom m2p^2 .
\]
For distinct nonopposite neighbors $i,j$ write $A$ for the cluster of $y$
with $0$ removed. The event that both edges of the path $i,i+j,j$ are open
is positively associated with $\{i\in A\text{ or }j\in A\}$. Together they
imply $i,j\in A$. Rearrangement gives
\[
     \Pp(i,j\in A)\ge\frac{p^2}{1+p^2}[\Pp(i\in A)+\Pp(j\in A)].
\]
Sum over unordered pairs, counting each neighbor $D-2$ times. By
\eqref{eq:rootm},
\[
 E(y)\ge (D-2)\left(1-\frac{(D-2)p}3\right)
                              \frac{p^3}{1+p^2}U(y).
\]
Inserting $U(y)\ge\tau(y)$ into \eqref{eq:gain} gives the recursion.
At the origin \eqref{eq:basic} is an equality. At $p=\pb,\Delta=0$ we have
$z=1$ and $1-t\le(D-2)/(D-1)$. After iteration the remainder
$J^{*n}*\tau_{\pb}$ tends uniformly to zero by $\chi_{\pb}<\infty$ and
$\int|\la|^n\to0$. This proves \eqref{eq:base}.
\end{proof}

\section{The leading term of the restoration expansion}\label{sec:modify}
We first change the initial measure in \eqref{eq:twosteps}. This will
allow us to separate a nearest-neighbor term from a remainder involving
two ways to join a pair of vertices. Recall the state functions
$e_f,b_f,F_f$ and the two restoration operators of
Section~\ref{sec:restore}.
\subsection{Modification of the initial measure}

Write $\alpha:=p/(Dq)$. For state functions $\varphi$ put
\begin{equation}\label{eq:xi}
 \begin{aligned}
 \nu\varphi&:=\suma\E[\1_{\{i\notin\CC_0\}}\varphi(i,\CC_0)],&
 \bar\nu\varphi&:=\suma\E[\1_{\{0\notin\CC_i\}}\varphi(0,\CC_i)],\\
 \xi&:=(\mu-\alpha\nu)K^\circ-\alpha\bar\nu,&
 g&:=\eta+\alpha t .
 \end{aligned}
\end{equation}
Use $\xi_0,\xi_*$ for the restrictions of $\xi$ to zero and nonzero
first coordinates, respectively. We prove positivity of $\xi$ in Lemma~\ref{le:xi}. For $y\ne0$ remove $0,y$ and sample percolation in the remaining
graph. Independently sample edges incident to the two roots with their
original law. Call an interior cluster successful if it has an open edge
to each root. A direct edge between the roots does not count as a cluster.
Define
\begin{equation}\label{eq:G}
  \mathsf M_y:=\E[\text{number of successful clusters}],\qquad
  D_y:=\suma[t-\tau^{-y}(0,i)],\qquad
  G_y:=\mathsf M_y-\tau(y)-\alpha D_y .
\end{equation}

\begin{prop}\label{pr:inverse}
For bounded $f$ with $f(0)=0$,
\begin{align}
            -(Qf)(0)&=g\suma f(i)-\xi F_f,\label{eq:mainid}\\
         \xi(e_f+b_f)&=g\suma f(i)+\sum_{y\ne0}G_y f(y).\label{eq:weighted}
\end{align}
All sums on the right converge absolutely. For such $f\ge0$, positivity
from Lemma~\ref{le:xi} also gives
\begin{equation}\label{eq:lower}
             -(Qf)(0)\ge p g\suma f(i)-q\sum_{y\ne0}G_y f(y)+\xi K F_f .
\end{equation}
\end{prop}
\begin{proof}
Given $\CC_0$, on $i\notin\CC_0$ the cluster of $i$ has the ordinary
percolation law on the complement. The analogous assertion holds in reverse.
When the two clusters coincide their sums of $Qf$ cancel in the difference.
Consequently
\[
      \nu F_f-\bar\nu F_f=\suma[f(i)-f(0)],\qquad
                 \nu e_f=(1-t)\suma f(i).
\]
Using \eqref{eq:FF} gives
\begin{align*}
  \nu K^\circ F_f+\bar\nu F_f
    &=\nu e_f-\nu F_f+\bar\nu F_f=-t\suma f(i),\\
  \xi F_f
    &=\mu e_f-\mu F_f+\alpha t\suma f(i)
      =g\suma f(i)+(Qf)(0).
\end{align*}

For \eqref{eq:weighted} fix $y\ne0$ and for finite $A$ let
\[
               h_y(A):=1-\1_{\{y\notin A\}}q^{-n_y(A)} .
\]
In any induced graph containing $y$ we have
$\E[h_y(\CC_z)]=\1_{\{z=y\}}$. For $z\ne y$, deletion of $y$ multiplies
the probability that a specified set $A$ is the cluster of $z$ by
$\1_{\{y\notin A\}}q^{-n_y(A)}$, by removing the closure requirement on
edges between $y$ and $A$. Summing with a further membership restriction gives
\begin{equation}\label{eq:dual}
        \E[\1_{\{i\in\CC_0\}}h_y(\CC_0)]
                         =\tau(i)-\tau^{-y}(0,i).
\end{equation}
The function $1-h_y$ is multiplicative on disjoint unions. At a record
$(u,A)$, write $C':=\CC_u^{-A}$ for the next increment. Then
\[
       h_y(A\cup C')-h_y(A)
          =\1_{\{y\notin A\}}q^{-n_y(A)}h_y(C').
\]
The conditional mean given the history at the record is $(e_y+b_y)(u,A)$,
by the deletion probability ratio in the complement when $y\notin A$.
Telescoping gives
\begin{equation}\label{eq:tel}
      K^\circ(e_y+b_y)(i,S)=\1_{\{i=y\}}-\E[h_y(\CC_i^{-S})].
\end{equation}

Apply \eqref{eq:tel} to $\mu$. The integral of the second term on the right
is the expected sum of $h_y$ over all initial increments. The cluster
containing $y$ in the graph with $0$ deleted contributes one if added.
Its expected contribution is $\tau(y)$, including the possible direct edge.
Compute the other contributions by removing both $0,y$. Conditional on
the interior partition, let an interior cluster $B'$ have $j,\ell$ neighbors
of the two roots, respectively. To contribute as an increment avoiding $y$
it must miss $y$ and join $0$. The conditional contribution is
\[
             q^\ell(1-q^j)(1-q^{-\ell})=-a_j a_\ell .
\]
The opposite root itself is excluded from these neighbor counts.
The right side is the negative of the success probability. Hence
\[
             \mu K^\circ(e_y+b_y)=\eta\1_{\nn}(y)+\mathsf M_y-\tau(y).
\]

For $\nu$ first condition on $\CC_0$, so the complement cluster in
\eqref{eq:tel} can be identified with $\CC_i$ in the original sample.
Using \eqref{eq:dual} gives
\begin{align*}
 \nu K^\circ(e_y+b_y)
 &=(1-t)\1_{\nn}(y)-\suma \E[\1_{\{i\notin\CC_0\}} h_y(\CC_i)]\\
 &=(1-t)\1_{\nn}(y)-\suma[\1_{\{i=y\}}-t+\tau^{-y}(0,i)]
   =D_y-t\1_{\nn}(y).
\end{align*}
Together with $\bar\nu(e_y+b_y)=0$ this proves \eqref{eq:weighted} for
point masses. Since $\xi$ has finite total variation and
$q^{-n_i(S)}\le q^{-D}$, summation against any bounded $f$ is absolutely
convergent. Finally, on the support of $\xi$ at a nonzero starting vertex
we have $n_i(S)\ge1$, because every recorded vertex has an open edge to
the preceding set. For $f\ge0$, positivity gives
$\xi e_f\le q\xi(e_f+b_f)$. Substitute this into \eqref{eq:mainid}
using \eqref{eq:FF} to obtain \eqref{eq:lower}.
\end{proof}
\subsection{Positivity and estimates with three arms}\label{sec:weight}

Recall that $a_j=1-q^j$, $D=2d$, $\alpha=p/(Dq)$,
$p\ge1/(D-1)$ and $Dp\le1.12$.

\begin{lem}\label{le:super}
The ratio $a_j/\sqrt j$ is nondecreasing on $1\le j\le D$.
In particular $a_j\ge\sqrt j\,p$. For nonnegative integers $m_i,n_i$
with $m:=\sum_i m_i\le D$ and $n:=\sum_i n_i\le D$ we have
\begin{equation}\label{eq:merge}
                 \sum_i a_{m_i}a_{n_i}\le a_m a_n.
\end{equation}
\end{lem}
\begin{proof}
Write $b_j:=a_j/p$. For $1\le j<D$,
\[
  \frac{b_j}{jq^j}=\frac1j\sum_{i=1}^j q^{-i}
       \le\left.\frac{q^{1-D}-1}{(D-1)p}\right|_{p=1.12/D}<2 .
\]
The average increases with $p,j$. At $p=1.12/D$ we have
$(D-1)p\ge1.04$ and $(D-1)p\le2q$, whence
\[
 (D-1)(-\log q)\le(D-1)p(1+p/(2q))\le1.12,\qquad e^{1.12}<3.08 .
\]
For the exponential bound use the Taylor polynomial through degree $6$
and bound the remainder by the seventh term times $1/(1-1.12/8)$.
Thus $b_{j+1}=b_j+q^j\ge(1+1/(2j))b_j$. For $mn>0$ the left side of
\eqref{eq:merge} is at most $a_ma_n\sum_i\sqrt{m_i n_i/(mn)}$, and
Cauchy--Schwarz finishes the proof.
\end{proof}

Set
\begin{equation}\label{eq:ell}
  \delta_1:=p^2-\alpha(1-p^2),\quad
  c_D:=1/2-1/D,\quad
  c_L:=\begin{cases}.87&d=7,\\1&d\ge8,\end{cases}\qquad
  \ell(z):=c_L L(z)+D\delta_1 J(z).
\end{equation}
Here $L$ is the kernel for distinct first edges in \eqref{eq:arms}.
Notice that $D\delta_1=p[(D-1)p-1]\ge0$.

\subsubsection*{A path with a marked endpoint}

The following observation saves a factor in dimension seven. Put
\begin{equation}\label{eq:rtilde}
 \kappa(z)=\begin{cases}12/13 & d=7,\ |z|_1\ge2,\\ 1&\text{otherwise},\end{cases}
 \qquad \widetilde r(z)=\kappa(z)r(z).
\end{equation}
On the event that a path from \(i\) to \(x\) exists in a prescribed
subgraph, choose a shortest open path \(\pi\), breaking ties in a fixed
order. Conditional on a specified \(\pi\), the probability that \(y\)
connects to \(\pi\setminus\{x\}\) by edges off \(\pi\) is at most
\begin{equation}\label{eq:lasttouch}
               \sum_{b\in\pi\setminus\{x\}}\kappa(x-b)\tau(y-b).
\end{equation}
Indeed, after opening the edges of the specified path, its selection
requires the failure of all earlier paths, a decreasing event in the
remaining edges. By Harris's inequality we can drop this conditioning
for an upper bound, then give the edges of \(\pi\) fresh independent
states. In this new configuration take the last vertex \(b\) of
\(\pi\setminus\{x\}\), in path order, connected to \(y\). If \(b\) is
not adjacent to \(x\), the edge to its successor must be closed.
Harris's inequality bounds this contribution by \(q\tau(y-b)\), and
\(q\le12/13\) in dimension seven. For a neighbor of \(x\) simply use
\(\tau(y-b)\). This proves \eqref{eq:lasttouch}, also for a path
selected in a graph with deleted vertices.

\begin{lem}\label{le:xi}
Both $\mu-\alpha\nu$ and $\xi=(\mu-\alpha\nu)K^\circ-\alpha\bar\nu$
are nonnegative. For $x\ne0$ and $y\ne x$ the first bound below holds,
and for $y\ne0$ the second holds,
\begin{align}
 \xi_*\{(x,A):y\in A\}
       &\le c_D\sum_{b\ne0,x} L(x,b)\widetilde r(x-b)\tau(y-b),\label{eq:xistar}\\
 \xi_0\{(0,A):y\in A\}
       &\le(\ell*\tau)(y)\qquad(y\ne0).\label{eq:xizero}
\end{align}
\end{lem}
\begin{proof}
Condition on the partition into clusters after deletion of $0$.
Fix $i\in\nn$ and write $A^-$ for the cluster of $0$ with only the edge
$0i$ forbidden. Take $0\in A,\ i\notin A$. Under this conditioning the
mass $\nu(i,A)$ is $q\Pp(A^-=A)$, with probabilities here conditional on
the partition. A record $(i,A)$ at the final position in the permutation
occurs precisely when $0i$ is open, $i$ is last and $A^-=A$.
These conditions are independent given the partition, giving mass
$(p/D)\Pp(A^-=A)$. Thus $\mu-\alpha\nu$ is the measure obtained by omitting
the last position. In particular $\xi_*\ge0$.

\lead{Returns to the origin}
Consider a cluster $A$ with $j$ neighbors of the origin in the graph with
$0$ deleted. In $K^\circ$ the origin, if deleted, is recorded first whenever
marked. Write $\E^{-0}$ for expectation on this deleted graph and $\pi$
for its cluster partition. For any bounded $\varphi$,
\begin{equation}\label{eq:weight}
     \xi_0\varphi=\E^{-0}\sum_{A\in\pi} w_{|A\cap\nn|}\varphi(0,A),\qquad
            w_j=(1+\alpha j)a_j^2-\alpha j .
\end{equation}
The coefficients in $\mu K^\circ,\nu K^\circ,\bar\nu$ are respectively
\[
                      a_j^2,\qquad j(1-a_j)a_j,\qquad j(1-a_j).
\]
For the first coefficient, conditional on the history at each $\mu$-record,
the initial complement cluster in $K^\circ$ has the law of the increment at
that record. Each deleted-root cluster occurs as an increment with probability
$a_j$, and the probability of marking $0$ in the new sample is again $a_j$.
For the second coefficient first condition on $\CC_0$. When $i\notin\CC_0$
the initial complement cluster can be replaced in law by $\CC_i$. Given
the deleted-root partition, if $A$ misses the root there are $j$ choices,
followed by marking $0$ with probability $a_j$. For $\bar\nu$ there is a
direct contribution when $A$ misses the root. The conditioning here is at
the history preceding each increment, before averaging over its distribution.

Since $\alpha\le p^2/(1-p^2)$, the lower bound below follows from
\lemr{le:super},
\begin{equation}\label{eq:wbound}
            0\le w_j\le j\delta_1+c_L p^2 j(j-1).
\end{equation}
For the upper bound, $w_1=\delta_1$ and for $j\ge2$,
\[
  jp-a_j\ge jp a_{j-1}/2\ge(j-1)p a_j/2,\quad
  1+\alpha j\le(1+(j-1)p/2)^2 .
\]
The first estimate uses $a_{j-1}/(j-1)\ge a_j/j$, and the second uses
$j/(Dq)\le j-1$. Hence $(1+\alpha j)a_j^2\le j^2p^2$, sufficient for
$c_L=1$. In dimension $7$ we have $1/168\le\alpha\le1/161$.
With $h_j:=j^{-1}\sum_{i=0}^{j-1}(12/13)^i$ we have $a_j\le jp h_j$,
and so
\[
 \frac{w_j-j\delta_1}{p^2j(j-1)}
 \le \frac{j(1+j/161)h_j^2-1-1/168}{j-1}<.867\qquad(2\le j\le14).
\]
For example, these comparisons can be made using
$h_j=13(1-(12/13)^j)/j$ and clearing the positive denominators.

Sum over $A$ containing $y$. The linear term of \eqref{eq:wbound} contributes
at most $\delta_1 U(y)/p\le D\delta_1(J*\tau)(y)$. The quadratic term counts
ordered distinct neighbors connected to $y$ with $0$ deleted. By the
three-arm estimate used in \eqref{eq:E}, its contribution is at most
$c_L(L*\tau)(y)$, proving \eqref{eq:xizero}.

\lead{Records away from the origin}
Condition again on the deleted-root partition for $\mu$. If a record $(i,S)$
has $x\in S\setminus\{0\}$, then $i$ and $x$ are in distinct clusters of that
partition. The cluster of $x$ was first added via some root edge $0j$,
$j\ne i$. With the last position omitted we must have
\[
  0i,0j\text{ both open},\qquad
  \operatorname{rank}(j)<\operatorname{rank}(i)<D .
\]
The order requirements have joint probability $1/2-1/D$. Sum over $j$
and average to obtain
\[
     (\mu-\alpha\nu)\{(i,S):x\in S\}\le c_D p\sum_{j\in\nn\setminus\{i\}}U_j(x).
\]
In the subsequent $K^\circ$ sample, a record $(x,A)$ requires a path from
$i$ to $x$ avoiding $0$, since $x$ has an open edge to the initial cluster
and $0\in S$. Choose the shortest such path in the graph with \(0\) deleted.
For \(y\in A\), \eqref{eq:record} gives a path from \(y\) to \(i\)
avoiding \(x\). Up to its first meeting with the chosen path it uses
only edges off that path. Use \eqref{eq:lasttouch} and then BK for the
two segments on either side of \(b\). The probability is at most
\[
                \sum_{b\ne0,x}\tau^{-0}(i,b)\widetilde r(x-b)\tau(y-b).
\]
The bound is independent of $S$. Multiply by the preceding estimate and sum
over $i$ to obtain \eqref{eq:xistar}.
\end{proof}

\subsection{The principal term for two roots}\label{sec:principal}

For $y\ne0$ write $s_y$ for the connection probability with the direct
edge $0y$ forbidden, and $K_y$ for the number of successful clusters in
\eqref{eq:G}. Then
\[
       \Pp(K_y\ge1)=s_y,\qquad
       s_y=\begin{cases}
           (t-p)/q&y\in\nn,\\
           \tau(y)&|y|_1\ge2.
       \end{cases}
\]
In the graph with both roots deleted, let $I,I'$ be the remaining
neighbor sets of the two roots. These may overlap. For each interior cluster
$A$ put
\[
 m_A:=|A\cap I|,\qquad n_A:=|A\cap I'|,\qquad W_A:=a_{m_A}a_{n_A}.
\]
Conditional on the interior partition the clusters succeed independently
with probabilities $W_A$.

\subsubsection*{Removing one successful cluster}

\begin{lem}\label{le:two}
In all the dimensions under consideration,
\begin{equation}\label{eq:massM}
              2(\mathsf M_y-s_y)\le\E[K_y(K_y-1)]\le\mathsf M_y^2 .
\end{equation}
Consequently if $s_y\le1/32$, then with $c_0:=13/25$,
\begin{equation}\label{eq:am}
                      s_y\le\mathsf M_y\le s_y+c_0 s_y^2.
\end{equation}
\end{lem}
\begin{proof}
The first inequality uses $2(k-1)_+\le k(k-1)$. Put
$\mu_A':=\Pp(A\text{ is an interior cluster})W_A$, so
$\sum_A\mu_A'=\mathsf M_y$. Given that $A$ is a successful cluster, the
remaining interior graph has independent percolation after deletion of $A$.
Realize it using an independent full sample with partition $\pi$, then
delete $A$ to get $\pi^{-A}$. By \eqref{eq:merge}, the sum of the $W$'s
over the pieces of each $F\in\pi$ is at most $W_F$. Hence
\[
        \E[K_y(K_y-1)]
           =\sum_A\mu_A'\E\left[\sum_{B'\in\pi^{-A}}W_{B'}\right]
           \le\sum_A\mu_A'\E\left[\sum_{F\in\pi}W_F\right]
           =\mathsf M_y^2 .
\]
For $s=s_y\le1/32$, the number $z:=s+c_0s^2$ satisfies $z-z^2/2\ge s$
since $(1+c_0/32)^2\le2c_0$. Also $\mathsf M_y\le Dp\le1.12$ by counting
open edges at the first root. If $\mathsf M_y>z$, subtraction gives
$(\mathsf M_y-z)(1-(\mathsf M_y+z)/2)\le0$, a contradiction.
\end{proof}

\subsubsection*{Nearest neighbors}

For $y=e$, let $j$ count the neighbors of $0$ other than $e$ in the cluster
of $e$ after deletion of $0$, and let $b_e:=U(e)-p=p\E[j]$. Uniform ordering gives
\begin{equation}\label{eq:eta}
       \eta=\E[a_{j+1}/(j+1)]\ge p(1-b_e/2),\qquad
                    t=p+q\E[a_j] .
\end{equation}
Conditional on attachment of the cluster, each of its $j+1$ neighbors is
equally likely to supply the first record. The lower bound uses the first
two terms of inclusion-exclusion.

In $D_e$ the term for $e$ itself gives $t$. For each of the other $j$
neighbors in this cluster, the connection is lost on deleting $e$ if
$0e$ is open and the other root edges to the cluster are closed. Every
simple path from $0$ to such a neighbor has to start in this cluster.
Using the chord bound $2a_j\le jp(1+q^{j-1})$ for $j\ge1$ gives
\[
         D_e\ge t+\E[pj q^j]\ge t+(2u-qb_e)_+,\qquad u=t-p.
\]
If $s_e\le1/32$, it follows from \eqref{eq:am} that
\begin{equation}\label{eq:Ge}
     G_e\le-p-\alpha[t+(2u-qb_e)_+]+p s_e+c_0s_e^2 .
\end{equation}
In particular
\begin{equation}\label{eq:gammageneral}
   D(pg-qG_e)\ge Dp\left[1-pb_e/2-u-c_0u^2/(pq)+t/(Dq)\right].
\end{equation}
In dimension $7$ we also keep the term involving $(2u-qb_e)_+$.

\subsubsection*{Counting at both ends for non-neighbors}

When $|y|_1\ge2$, \eqref{eq:weighted} and $\xi\ge0$ give $G_y\ge0$.
Also $G_y\le\mathsf M_y-s_y$ by definition. For $d\ge8$ we use only
\begin{equation}\label{eq:wideG}
          0\le G_y\le c_0\tau(y)^2 \qquad(s_y\le1/32).
\end{equation}
For the remainder of this appendix take $d=7$, so $D=14$. Write
\[
     U_i:=p\tau^{-0}(i,y),\quad
     \widetilde U_j:=p\tau^{-y}(j,0),\quad
     N_{ij}:=p^2\tau^{-\{0,y\}}(i,j)\qquad(i\in I,\ j\in I').
\]
These are the probabilities with a prescribed first edge, a prescribed
last edge, and both prescribed, respectively. Here $U_i$ suppresses the
argument $y$. Reflection $z\mapsto y-z$ exchanges the two ends, so both
families have sum $U(y)$ and the same sum of squares. Let $\mathcal V_y$
be any nonnegative lower bound on $\sum_i(U_i-U(y)/14)^2$.

\begin{prop}\label{pr:both}
For $|y|_1\ge2$ in dimension $7$,
\begin{equation}\label{eq:Goff}
          G_y\le\frac{18}{49}\mathsf M_y^2-\frac67\mathcal V_y+
                                             \frac37\sum_{i,j}N_{ij}^2 .
\end{equation}
\end{prop}

\begin{proof}
\lead{The change under merging}
First condition on the interior partition and the family $\mathcal T$
of interior clusters attached to $y$. Put $m:=\sum_{A\in\mathcal T}m_A$.
With $y$ absent, a neighbor in $A$ is disconnected from $0$ with probability
$q^{m_A}$. Restoring $y$ merges the clusters of $\mathcal T$, changing the
disconnection probability for their neighbors to $q^m$. Hence
\begin{align*}
 D_y&=\E\left[\sum_{A\in\mathcal T}m_A q^{m_A}-m q^m\right],\\
 G_y&=\E\left[\sum_{A\in\mathcal T}\psi(m_A)-\psi(m)\right],
       \qquad \psi(j):=a_j-\alpha j q^j .
\end{align*}
Set $f_j:=jpq^{j-1}/a_j$ for $j\ge1$ and $f_0:=0$. On positive integers
$f_j$ is nonincreasing and at most one, since its reciprocal is the mean
of $1,q^{-1},\ldots,q^{1-j}$. Let $L_0(i,j):=\psi(i)+\psi(j)-\psi(i+j)$.
Direct expansion gives
\begin{align*}
 L_0(i,j)&=a_i a_j(1-(f_i+f_j)/14),\\
 L_0(i,j)+L_0(i,k)-L_0(i,j+k)
           &=a_i a_j a_k(1-(f_i+f_j+f_k)/14)\ge0 .
\end{align*}
Adding clusters one at a time bounds the total difference by the sum of
the differences over unordered pairs. Averaging the independent attachments
to $y$ gives
\begin{equation}\label{eq:jointW}
 2G_y\le\E\sum_{\substack{A,F\in\pi\\ A\ne F}}W_A W_F H_{AF},\qquad
 H_{AF}:=1-(f_{m_A}+f_{m_F})/14 .
\end{equation}
Only terms with $W_AW_F>0$ matter. For them $H_{AF}$ is nonnegative and
nondecreasing in both neighbor counts.

\lead{Cost of shared neighbors}
For $0\le k\le\min(n,m)$ and $1\le n,m\le14$ we claim
\begin{equation}\label{eq:overlap}
      \frac12\left(\frac{a_{n-k}^2}{a_n^2}+\frac{a_{m-k}^2}{a_m^2}\right)
            \le\left(1-\frac{k}{b_nb_m}\right)^2,\qquad b_i:=a_i/p .
\end{equation}
The parenthesis on the right is nonnegative. By \lemr{le:super} the left
side is at most $1-k(1/n+1/m)/2$. It suffices to consider $1\le k\le n\le m$.
For $n\ge2,m\ge3$, $b_nb_m/\sqrt{nm}\ge b_2b_3/\sqrt6\ge2$ suffices.
For $n=m=2$ use $b_2^2\ge(48/25)^2>2+\sqrt2$. If $n=1$ then $k=1$.
For $m=1$ there is equality and for $m=2$ we need only $1/2\le q^2$.
For $m=3$ the left side is at most $1/3$ and $b_3\ge8/3$.
For $m\ge4$ it is at most $1/2$ and $b_m\ge7/2$.

As in the proof of \lemr{le:two}, take a successful cluster $A$, then delete
$A$ from a cluster $F$ of another independent sample. Put
$k:=|A\cap F\cap I|$ and $\ell':=|A\cap F\cap I'|$.
By \eqref{eq:merge} and monotonicity, the total contribution of the
remaining pieces of $F$ is at most
\[
             H_{AF}a_{m_F-k}a_{n_F-\ell'} .
\]
Thus the right side of \eqref{eq:jointW} is at most
\[
 \sum_{A,F}\mu_A'\mu_F'H_{AF}
           \frac{a_{m_F-k}}{a_{m_F}}\frac{a_{n_F-\ell'}}{a_{n_F}}.
\]
These two clusters are from independent samples and may intersect.
By exchange symmetry we can average the products of ratios for the two
orders. Apply Cauchy--Schwarz to this average and then \eqref{eq:overlap}
at each end to bound it, after summation, by
\begin{equation}\label{eq:jointAF}
    \sum_{A,F}\mu_A'\mu_F'H_{AF}(1-X_{AF})(1-Y_{AF}),\qquad
    X_{AF}:=\frac{k p^2}{a_{m_A}a_{m_F}},\quad
    Y_{AF}:=\frac{\ell'p^2}{a_{n_A}a_{n_F}} .
\end{equation}

\lead{Summation}
Split $H_{AF}$ into $6/7$ and a nonnegative remainder. The unweighted sum
for the constant part is
\[
  \sum_{A,F}\mu_A'\mu_F'(1-X_{AF})(1-Y_{AF})
       =\mathsf M_y^2-\sum_i U_i^2-\sum_j\widetilde U_j^2+\sum_{ij}N_{ij}^2 .
\]
For example $\sum_{A\ni i}\mu_A'p/a_{m_A}=U_i$. The product term uses
$\sum_{A\ni i,j}\mu_A'p^2/(a_{m_A}a_{n_A})=N_{ij}$, including $i=j$
for a common neighbor. In the remainder drop both discounts. The inequality
$2a_j\le jp(1+q^{j-1})$ gives
\[
       \sum_A\mu_A'(1-f_{m_A})
        \le\sum_A\mu_A'(m_Ap/a_{m_A}-1)=U(y)-\mathsf M_y .
\]
Consequently \eqref{eq:jointAF} yields
\[
 G_y\le\frac37\left(\mathsf M_y^2-2U(y)^2/14-2\mathcal V_y+\sum N_{ij}^2\right)
                +\frac{\mathsf M_y}{14}(U(y)-\mathsf M_y).
\]
Subtracting the right side of \eqref{eq:Goff} leaves
$-(6U(y)-\mathsf M_y)(U(y)-\mathsf M_y)/98\le0$, as desired.
\end{proof}

\section{The remainder of the restoration expansion}\label{sec:pair}

The remaining term in \eqref{eq:lower} is $\xi K F_f$.
The identity $F_f=e_f-KF_f$ generates an alternating series.
We will control its two signs separately. For the lower bound in
dimension seven, it is important to pair two consecutive terms before
taking absolute bounds. For the upper bound it suffices to control a
second moment of the positive coefficients.

\subsection{A frequency bound for a measure of given mass and moment}
Recall $s=\sigma(k)>0$ and the weight $w$ in \eqref{eq:w}.
\begin{lem}\label{le:phase}
If a nonnegative measure $\nu'$ has mass and second moment at most $m,v'$,
respectively, then
\begin{equation}\label{eq:phase}
   s^{-1}\sum_x\nu'(x)w(x)
          \le\cP_s(v',m):=\min\left\{\frac{2m}s,
          \frac{v'}{1+s(v'-2dm)_+/(6m)}\right\}.
\end{equation}
The bound is zero for $m=0$. It is nondecreasing in $v',m$ and
nonincreasing in $s>0$.
\end{lem}
\begin{proof}
Average $\nu'$ over the group. This preserves the left side, the mass
and the second moment. Write $A(k):=\sum_x\nu'(x)(1-\cos(k\cdot x))$.
We have $A(k)\le\min(2m,v'\sig(k))$. It suffices to consider
$A(k)>0$ and $v'>2dm>0$. The double-angle identity and Cauchy--Schwarz give
\[
    A(k)\le4A(k/2)-2A(k/2)^2/m.
\]
Also $\sig(k)\ge4\sig(k/2)-2d\sig(k/2)^2$, since the sum of squares of
nonnegative numbers is bounded by the square of their sum. Since $|k_i|\le\pi$,
$\sig(k)\ge2\sig(k/2)$. Thus $A(k/2)>0$ and
\[
 \frac1{A(k)}-\frac1{4A(k/2)}\ge\frac1{8m},\qquad
 \frac1{\sig(k)}-\frac1{4\sig(k/2)}\le\frac d4 .
\]
Taking $L':=\inf_{k:A(k)>0}(1/A(k)-1/(v'\sig(k)))\ge0$ gives
\[
        L'\ge L'/4+1/(8m)-d/(4v'),\qquad L'\ge1/(6m)-d/(3v').
\]
Rearranging proves \eqref{eq:phase}. For monotonicity the only potentially
decreasing dependence on $v'$ is in the second term when $v'>2dm$ and
$2ds>6$. There it decreases to $6m/s$, always above the first term.
\end{proof}

\subsection{Pairing at the last edge}
This subsection is used only for $d=7$. Let
$\beta:=351/400$, $h:=3/5$, and use the uniformly ordered restoration
operator $K$ of Section~\ref{sec:restore}. We compare consecutive orders of
restoration on the same test function.

\subsubsection*{Probability of recording a marked vertex}

Given $H_0=\CC_i^{-S}$, write $j_x:=n_x(H_0)$ on its complement and let
$I_x$ be the mark indicator, set to zero outside $S$. The marks and the
states of the edges internal to the complement are conditionally independent.
The success probability of $I_x$ is at most $1-q^{j_x}$. For a finite induced
subgraph $G$ of the complement set
\[
             R_G(x):=\prod_{v\in\CC_x^G}(1-I_v/2)
\]
where $\CC_x^G$ is the open cluster in $G$. If $j_x+\deg_G(x)\le13$, then
\begin{equation}\label{eq:prod}
                   \E[R_G(x)\mid H_0]\ge13/20 .
\end{equation}
We prove this by induction on the number of vertices. For the edge
indicators $\omega_{xy}$,
\[
 R_G(x)\ge(1-I_x/2)\prod_{y\sim_G x}
             (1-\omega_{xy}+\omega_{xy}R_{G-x}(y)).
\]
A cluster reached through several neighbors contributes repeatedly on
the right, which can only decrease the product. All nonnegative factors
are decreasing, so positive association applies. The edge $xy$ is independent
of $R_{G-x}(y)$ and $j_y+\deg_{G-x}(y)\le13$. The inductive lower bound
on the conditional expectation is therefore
\[
       \tfrac12[1+(.92)^{j_x}](243/250)^{13-j_x}\ge13/20.
\]
Here $1-.08(1-13/20)=243/250$. Check the last inequality directly for
$j_x=0,\ldots,13$, also covering the initial case with no neighbors.

Given $I_u=1$, we have $j_u\ge1$, so the complement degree of $u$ is at most
$13$. Omitting the factor at $u$ itself in the product and applying the
subgraph estimate gives
\[
    \E[2^{1-M_u}\mid H_0,I_u=1]\ge(243/250)^{13},
\]
where $M_u$ counts the marks in the exterior cluster of $u$. Use bounded
convergence along finite exhaustions. Given the exterior graph and the marks,
the probability of recording $u$ is $1/M_u\ge2^{1-M_u}$. Since
$\beta(243/250)^{13}\ge h$, whenever $\beta w\le f\le w$ we get
\begin{equation}\label{eq:paidbase}
        Ke_f(i,S)\ge h\sum_{u\in S}\Pp(I_u=1)w(u).
\end{equation}

\subsubsection*{A subtraction confined to the last edge}

For $0\le p_a\le p$ put
\[
  a(z):=p_a\1_{\nn}(z),\quad B_w(b,u):=\sum_y\tau(y-b)r(y-u)w(y),\quad
  P_h(b,u):=[B_w(b,u)-h w(u)]_+ .
\]
\begin{lem}\label{le:last}
If $\beta w\le f\le w$, then
\begin{align}
 &(K^2 e_f-Ke_f)(i,S)\notag\\
 &\quad\le\sum_{u\in S}\sum_{b\ne u}\tau(i-b)
   \left[(\widetilde r(b-u)-a(b-u))B_w(b,u)+a(b-u)P_h(b,u)\right].\label{eq:paid}
\end{align}
When $b\sim u$ and $H(e)<h$ we also have
\begin{equation}\label{eq:phasecost}
 P_h(b,u)\le sW,\qquad
 W:=C(e)+B(e)/4+B(e)^2/(4(h-H(e))).
\end{equation}
\end{lem}
\begin{proof}
The event $I_u=1$ says exactly that $i$ connects to $u$ with
$S\setminus\{u\}$ deleted. In that graph choose the first simple open path
$\pi$ in order of length, with a fixed order within each length. Conditional
on a specified path being chosen, increasing events on edges off the path
have probability at most their original probability. After fixing the path
edges open, failure of all earlier paths is a decreasing event on the
remaining edges.

If the first restoration records $(u,A)$, the probability of recording $y$
in the next restoration is at most $\1_{\{y\in A\}}r(y-u)$. By
\eqref{eq:record}, $A\subseteq\CC_i^{-u}$. Relax the first record requirement
to $I_u=1$. If \(y\in\CC_i^{-u}\), a path from \(y\) to \(i\) avoiding \(u\)
meets \(\pi\setminus\{u\}\) using only edges off \(\pi\) up to the
first contact. Apply \eqref{eq:lasttouch} with \(x=u\) to obtain
\[
 K^2 e_f(i,S)\le\sum_{u\in S}\E\left[
       \1_{\{I_u=1\}}\sum_{b\in\pi\setminus\{u\}}\kappa(u-b)B_w(b,u)\right].
\]
We are no longer conditioning on $H_0$, on the marks or on an actual record.
Subtract the one-restoration lower bound \eqref{eq:paidbase}. Each chosen
path has exactly one penultimate vertex \(b\), where \(\kappa(u-b)=1\).
At this vertex we may replace
$B_w(b,u)$ by $P_h(b,u)$.

The probability that $b$ is penultimate is at most $\tau(i-b)p$, since
the preceding segment avoids $bu$. If $b\sim u$ occurs earlier, $bu$ must
be closed or the path could be shortened. Given that $bu$ is closed the two
segments still have disjoint witnesses. The probability of this latter case
is at most
\[
  q\,\tau(i-b)\Pp(b\conn u\text{ without }bu\text{})
                  =\tau(i-b)(\tau(b-u)-p).
\]
For all other vertices use two-arm BK. This proves \eqref{eq:paid} for
$p_a=p$. Decreasing $p_a$ preserves the upper bound since $P_h\le B_w$.

For \eqref{eq:phasecost} put $x:=y-u,\ z:=b-u$. Expand
$1-\cos(k\cdot(u+x))$ and average over signed permutations of $k$.
The first term is $w(u)H(z)$. The term containing the product of a cosine
and $1-\cos(k\cdot x)$ is bounded by
\[
      s\sum_x |x|^2\tau(x-z)\tau(x)=s(C(z)+B(z)/4)
\]
since $|z|=1$. In the sine term restore $x=0$ and pair $x$ with $z-x$
to get
\[
   \left|\sum_x\tau(x-z)\tau(x)\sin(k\cdot x)\right|
                         \le B(z)|\sin(k\cdot z/2)|.
\]
The mean square of the sine on the right is $s/2$, while that of
$\sin(k\cdot u)$ is at most $2w(u)$. Thus the sine term is bounded by
$B(e)\sqrt{s w(u)}$. Add $-(h-H(e))w(u)$ and maximize over $\sqrt{w(u)}$
to get \eqref{eq:phasecost}.
\end{proof}

\subsection{Mass and second moments of the restoration expansion}\label{sec:chains}

The matrix indices $z,z'$ below are nonzero lattice points. Put
\[
 \cB(z,z')=B(z-z'),\qquad \cC(z,z')=C(z-z'),\qquad
 \cA=\cB\diag(\widetilde r),\qquad \cA_a=\cB\diag(\widetilde r-a).
\]
In dimension $7$ take $a$ from \lemr{le:last} and assume $H(e)<h$.
For $d\ge8$ put $a=0$. In this section assume the contraction in
\begin{equation}\label{eq:contraction}
       \rho=\sup_{z\ne0}(B*\widetilde r)(z)<1,\qquad
       V_j=\sum_{\substack{m\ge0\\m\equiv j\ (2)}}\cA^m,\quad j=0,1.
\end{equation}
The row sum of $\cA$ at $z$ is $(B*\widetilde r)(z)\le M(z)$, so the series converge
both on bounded columns and acting from the right on summable rows.
Read subscripts of $V$ modulo $2$.

\subsubsection*{Bounds at a fixed number of restorations}

For $j=0,2$ set $P_j(z):=\sum_i |i-z/2|^j L(i,i-z)$, with weight
identically one for $j=0$. Define
\begin{equation}\label{eq:W}
 \begin{gathered}
 W_*(i,z)=c_D\widetilde r(z)L(i,i-z),\qquad
 W_0(i,z)=\1_{\{i=0\}}\ell(z),\\
 \lambda_*=c_D\widetilde r P_0,\qquad\lambda_0=\ell,\qquad
                         \lambda_\circ=\lambda_*+\lambda_0 .
 \end{gathered}
\end{equation}
The last three quantities are rows, distinct from the frequency function
$\la(k)$. For $\iota\in\{*,0\}$ and $v'\ne i$, \lemr{le:xi} gives
\begin{equation}\label{eq:Wh}
       \xi_\iota\{(i,S):v'\in S\}\le
                           \sum_z W_\iota(i,z)\tau(i-v'-z).
\end{equation}
For $\iota=0$ we used evenness of $\ell$.

Let $i_0=i,i_1,\ldots,i_n$ be a sequence of recorded vertices starting
under $\xi$ with $n\ge1$ further restorations. Write
$r'_j:=(-1)^j(i_j-i_{j-1})\ne0$. At $i_{j-1}$, to record $i_j$ with
$i_{j+1}$ in its recorded set, first $i_j$ must belong to the input
deleted set. By \eqref{eq:record} there must also be a path from $i_{j-1}$
to $i_{j+1}$ avoiding $i_j$ and a connection from $i_j$ to that path.
Select the shortest path from \(i_{j-1}\) to \(i_j\) and apply
\eqref{eq:lasttouch} to \(i_{j+1}\), then BK to the two path segments
at \(b\ne i_j\). As in the proof of \eqref{eq:xistar}, the
conditional probability of the additional requirements is at most
\[
                 \sum_{z_j\ne0}\tau(r'_j-z_j)\widetilde r(z_j)\tau(r'_{j+1}-z_j),
                 \qquad z_j=(-1)^j(i_j-b).
\]
In the last restoration the probability of recording the specified vertex
is at most $r(r'_n)$ given eligibility. Eligibility means only membership
in the input deleted set, with no edge information from this restoration.

Apply these estimates in reverse order. A specified vertex can be recorded
at most once in each restoration and subsequent restorations use independent
samples. By \eqref{eq:Wh}, for any bounded nonnegative $\varphi$,
$\xi_\iota K^n e_\varphi$ is at most the sum of
\begin{equation}\label{eq:chain}
 \begin{split}
 &W_\iota(i,z_0)
     \prod_{j=1}^{n-1}[\tau(r'_j-z_{j-1})\tau(r'_j-z_j)\widetilde r(z_j)]\\
 &\hspace{17mm}\cdot\tau(r'_n-z_{n-1})r(r'_n)
                 \,\varphi\left(i+\sum_{j=1}^n(-1)^j r'_j\right)
 \end{split}
\end{equation}
over $i$, nonzero $z_0,\ldots,z_{n-1}$ and nonzero $r'_1,\ldots,r'_n$.

Adding the zero term for each internal $r'_j$ and summing gives
$\cB(z_{j-1},z_j)$. At the right endpoint the sum without the test
function is $H(z_{n-1})$. Hence
\[
         \xi K^n\1\le\lambda_\circ\cA^{n-1}H
           \le\norm{\lambda_\circ}_1\rho^{n-1}\norm H_\infty .
\]
Both norms are finite at fixed subcritical $p$ by \eqref{eq:u} and
$\chi<\infty$. Since $F_f$ is bounded, iteration of \eqref{eq:FF}
gives the absolutely convergent expansion
\begin{equation}\label{eq:series}
                   \xi K F_f=\sum_{n\ge1}(-1)^{n-1}\xi K^n e_f .
\end{equation}

\subsubsection*{Bounds for the two signs}

Since $\eta\le p$, we can choose a finite $\Gamma\ge Dg$. Put
\[
               \eps(x)=\1_{\{x\ne0\}}[-Q(x)-\Gamma J(x)]_+.
\]
By \eqref{eq:mainid}, \eqref{eq:FF} and \eqref{eq:series}, $\eps(x)$
is bounded pointwise by the sum of the masses at $x$ of the first-coordinate
marginals of $\xi K^n$ for odd $n$. We call this the positive estimate.
For $d\ge8$ set $\beta:=0$, keeping $\beta=351/400$ in dimension $7$.
For the negative estimate, given $\beta w\le f\le w$, we bound
\begin{equation}\label{eq:pair}
              -\xi K F_f=\sum_{j\ge0}\xi K^{2j}(K^2 e_f-K e_f).
\end{equation}
In dimension $7$ apply \eqref{eq:paid} inside the parentheses.
For $d\ge8$ just drop the subtracted term. For $n=2j+2$ we obtain
the following two nonnegative sums.
\begin{enumerate}
\item In \eqref{eq:chain} take $\varphi=w$, replacing just $\widetilde r(z_{n-1})$
by $\widetilde r(z_{n-1})-a(z_{n-1})$. In the last two restorations,
$u=i_{n-1}$, $z_{n-1}=b-u$, $r'_{n-1}=i_{n-2}-u$ and $r'_n=i_n-u$.
Summing over $r'_n$ gives $B_w(b,u)$.
\item Define the nonnegative column
\[
          D_*(z)=\begin{cases}
                a(z)W,&d=7,\\
                0,&d\ge8 .
          \end{cases}
 \]
In \eqref{eq:chain} replace the factors from $\widetilde r(z_{n-1})$ through the
terminal test by $sD_*(z_{n-1})$, with no sum over $r'_n$.
This uses \eqref{eq:phasecost}.
\end{enumerate}
Only the first sum remains for $d\ge8$.

\lead{Mass}
Sum the internal variables and sort according to the parity of the number
$n-1$ of matrix factors. Put
\begin{equation}\label{eq:mm}
 m_+:=\lambda_\circ V_0 H,\qquad
 m_-:=\lambda_\circ V_0\cA_a H,\qquad q_*:=\lambda_\circ V_0\cB D_* .
\end{equation}
Then $\sum_x\eps(x)\le m_+$. In the negative estimate the mass of the
first sum with $w$ removed is at most $m_-$ and the second sum is at most
$sq_*$.

\lead{Second moments}
Use $e'=0$ for the positive estimate and $e'=1$ for the first sum in
the negative estimate. Let $a^{(0)}:=0,\ a^{(1)}:=a$, and set
\[
 K_*=C-|\cdot|^2\tau/4,\quad K_0=C,\qquad
 R_{*,e'}=(\widetilde r-a^{(e')})H,\quad R_{0,e'}=(\widetilde r-a^{(e')})B,\quad
 \ell_2=|\cdot|^2\ell .
\]
Define
\begin{equation}\label{eq:vv}
 \begin{aligned}
 I_{\iota,0}&=\lambda_\iota V_0 K_\iota,\qquad
             I_{\iota,1}=\lambda_\iota V_0\cA_a K_\iota,\\
 II_{*,e'}&=R_{*,e'}V_{e'}\,c_D  P_2,\\
 II_{0,e'}&=\tfrac14 R_{0,e'}V_{1-e'}\cB\ell_2^\top
                  +\tfrac14\1_{\{e'=0\}}\sum_z\ell_2(z)B(z),\\
 III_{\iota,e'}&=\sum_{j=0}^1
             (\lambda_\iota V_j)\cC(R_{\iota,e'} V_{1-e'-j})^\top,\\
 v_{e'}&=\sum_{\iota\in\{*,0\}}(I_{\iota,e'}+II_{\iota,e'}+III_{\iota,e'}).
 \end{aligned}
\end{equation}

\begin{prop}\label{pr:cost}
Under \eqref{eq:contraction},
\begin{align}
        \sum_x |x|^2\eps(x)&\le v_0,\label{eq:v0}\\
        -\xi K F_f/s&\le\cP_s(v_1,m_-)+q_*
                                  \quad (\beta w\le f\le w,\ s>0).\label{eq:cost}
\end{align}
\end{prop}
\begin{proof}
Write the terminal coordinate in \eqref{eq:chain} as
\[
     (i-z_0/2)+\sum_{j=1}^{n-1}(-1)^j
        (r'_j-(z_{j-1}+z_j)/2)+(-1)^n(r'_n-z_{n-1}/2).
\]
Take the squared norm first, so that nonnegativity permits adding terms
with internal $r'_j=0$. For fixed summation indices $z_0,\ldots,z_{n-1}$,
each internal displacement has mass
$B(z_{j-1}-z_j)$, unnormalized first moment zero and second moment
$C(z_{j-1}-z_j)$ by reflection about its midpoint.

For the $*$ part, reflection and exchange symmetry in \eqref{eq:arms}
make the first moment at the left endpoint zero under $i\mapsto z_0-i$.
Its second moment is $c_D\widetilde r(z_0)P_2(z_0)$. The right endpoint has mass $H$
and second moment $K_*$, obtained by removing the term $r'_n=0$ from
the full sum with last factor $\tau$.

For the $0$ part the left displacement is $-z_0/2$. For the second moment
only, replace $r(r'_n)$ by $\tau(r'_n)$ and include $r'_n=0$. This adds
a nonnegative contribution before expansion of the square. The right
endpoint now has zero first moment, mass $B$ and second moment $C$.
Thus in both cases all mixed terms vanish. Both right endpoints still use
$H$ in the original mass estimate \eqref{eq:mm}.

Insertion of the right second moment gives $I$. For the left second
moment in the $*$ case sum from right to left, starting with $R_{*,e'}$.
Each reversed transition places its factor $\widetilde r$ at the arrival site, giving
$II_{*,e'}$. For $n=1$ the row $R_{*,0}$ itself supplies the left factor $\widetilde r$.
In the $0$ case there is no left factor $\widetilde r$, so for $n\ge2$ the last
reversed transition is $\cB$, preceded by $n-2$ steps of parity $1-e'$.
The separate $n=1$ term completes $II_{0,e'}$. For an internal insertion
of $\cC$, sum from each end. The remaining step counts add to $n-2$, giving
the two parity assignments in $III$. After cancellation of mixed terms
all these rearrangements involve nonnegative sums.

This proves \eqref{eq:v0} and bounds the second moment of the first sum
in the negative estimate by $v_1$. Apply \lemr{le:phase} to that sum and
add the second sum. For $d\ge8$ we use only the coarser upper bound $v_1$
in \eqref{eq:cost}, directly from $w(x)\le s|x|^2$.
\end{proof}

\subsection{Closing the second moment estimates}\label{sec:moments}

The estimate for $v_0$ in \eqref{eq:vv} uses $C$, while the estimate for
$C$ uses the second moment of $\eps$. To remove this dependence we rescale
by the actual second moment at fixed subcritical parameter.

\subsubsection*{Directional differentiation}

For a unit vector $u$ put $j_u(x):=-(u\cdot x)^2Q(x)$ and
$j(x):=-|x|^2Q(x)$. For $z\ne0$ take $u=z/|z|$. We have
\begin{align}
 C(z)&=(j*T)(z)/3+|z|^2 B(z)/12\qquad(\text{including }z=0),\label{eq:C}\\
 |z|^2B(z)&\le2(j_u*T)(z)+3C(0)/d.\label{eq:dir}
\end{align}
Differentiating $\wh Q X=1$ gives
$\partial_u^2 X^2=6(\partial_u X)^2-2X^3\wh j_u$.
By Fourier inversion,
\[
    (u\cdot z)^2B(z)=2(j_u*T)(z)-6D_u(z),\qquad
    D_u(z)=\sum_x(u\cdot x)(u\cdot(x-z))\tau(x)\tau(x-z).
\]
Sum over an orthonormal basis and use
$x\cdot(x-z)=|x-z/2|^2-|z|^2/4$ to get \eqref{eq:C}.
In the direction of $z$, only $0<u\cdot x<|z|$ can give negative terms
in $D_u$. Pair $x,z-x$ and apply Cauchy--Schwarz to get
\[
        -D_u(z)\le\sum_{u\cdot x>0}(u\cdot x)^2\tau(x)^2=C(0)/D .
\]
The equality uses central reflection and signed permutation symmetry.
This proves \eqref{eq:dir}.

\subsubsection*{The initial rows and their moments}

We first give the unscaled inequalities. Recall that
$P_j(z)=\sum_i|i-z/2|^jL(i,i-z)$ for $j=0,2$. Set
\[
 f_0:=Dp^2,\qquad g_0:=2f_0t,\qquad L_2(x):=|x|^2L(x),\qquad
 L^{[j]}:=\sum_x |x|^j L(x)\quad(j=0,2),
\]
with zeroth weight identically one. Then
\begin{align}
 P_0(z)\le{}&F(z)+(L*H)(z)+\tfrac14(L*L*B)(z)
                    -f_0 B(z)+g_0(J*B)(z),\label{eq:P0}\\
 P_2(z)\le{}&(1-f_0)C(z)-|z|^2\tau(z)/2-f_0 B(z)
                    +(L*C)(z)+\tfrac14(L_2*B)(z)\notag\\
       &+\tfrac14(L*L*C)(z)+\tfrac14(L_2*L*B)(z)
                         +g_0[J*(C+B/4)](z).\label{eq:P2}
\end{align}
In $P_j$ use $U\le r+L*\tau/2$. The product of two $r$ factors gives mass
$F(z)$ and, by removal of the endpoints, centered second moment
$C(z)-|z|^2\tau(z)/2$. The mixed product $r(x)\tau(x-z+b)$ has centered
second moment
\[
         C(z-b)+|b|^2B(z-b)/4-|z|^2\tau(z-b)/4 ,
\]
and we may drop the last term. The product
$\tau(x-b)\tau(x-z-b')$ gives $C(z-b+b')+|b+b'|^2B(z-b+b')/4$.
Apply $|b+b'|^2\le2|b|^2+2|b'|^2$ and symmetry of $L$ for the
corresponding positive terms.

For the subtraction $\sum_{i\adj0}U_i(x)U_i(x-z)$ use \eqref{eq:E} on
both factors and $(a-b)_+(c-d')_+\ge ac-bc-ad'$ for nonnegative arguments.
Shifting both $\tau$ factors by the same neighbor gives mass $B(z)$ and
second moment $C(z)+B(z)$. Shifting just one gives $B(z\pm i)$ and
$C(z\pm i)+B(z\pm i)/4$, respectively. This proves \eqref{eq:P0} and
\eqref{eq:P2}.

Write $b_{\ne0}:=\sup_{z\ne0}(L*B)(z)$ and put
\begin{equation}\label{eq:E2}
 E_2:=\sum_x |x|^2r(x)(L*\tau)(x)=
             \sum_z L(z)[C(z)+|z|^2B(z)/4].
\end{equation}
The equality uses reflection about the midpoint, with zero contribution
from $x=0$. We also have
\begin{align}
 L^{[0]}&\le h_p^2(v-1),\notag\\
 L^{[0]}&\le(1-f_0)v-1+g_0 B(e)
            +\sum_z L(z)H(z)+L^{[0]} b_{\ne0}/4,\label{eq:L0}\\
 L^{[2]}&\le(1-f_0)C(0)+(1+h_p)E_2/2
                  -f_0 v+g_0[C(e)+B(e)/4],\label{eq:L2}\\
 \sum_z r(z)P_0(z)&\le(1-f_0)r^{*3}(0)-2f_0(v-1)
               +\sum_z L(z)(\tau*r*r)(z)\notag\\
          &\qquad+\tfrac14 (L^{[0]})^2\sup_z M(z)+g_0(J*M)(0).\label{eq:massP}
\end{align}
For the first two bounds use \eqref{eq:u} and \eqref{eq:P0} at the origin,
since $P_0(0)=L^{[0]}$ and $L(0)=0$. For \eqref{eq:L2}, by \eqref{eq:u}
and \eqref{eq:E},
\[
                 0\le U^2-r^2\le (1+h_p)r(L*\tau)/2.
\]
Multiply by $|x|^2$, sum and subtract the lower bound for the contribution
of $\sum_i U_i^2$ used in \eqref{eq:P2} at the origin. Finally multiply
\eqref{eq:P0} by $r$ and sum, using $M(0)=r^{*3}(0)+2(v-1)$ for \eqref{eq:massP}.

\subsubsection*{Scaling by the actual second moment}

In dimension $7$ assume $m_+\le m_0:=.0177$ in \eqref{eq:mm}. This can be
checked using only \eqref{eq:P0}, \eqref{eq:L0}, \eqref{eq:massP} and data
without spatial moments. No such assumption is needed for $d\ge8$. Put
\begin{equation}\label{eq:theta}
            m_2:=\begin{cases}.227&d=7,\\ .275&d\ge8,\end{cases}\quad
            \theta=\max\left(1,\frac{\sum_x|x|^2\eps(x)}{m_2}\right),
            \qquad \omega(x)=|x|^2\eps(x)/\theta .
\end{equation}
Subcritical smoothness makes $\theta$ finite. The nonnegative function
$\omega$ is $\cG$-invariant, $\omega(0)=0$, $\sum\omega\le m_2$.
In dimension $7$ we also have $\sum_{x\ne0}|x|^{-2}\omega(x)\le m_0$.

We use bars and underlines for upper and lower bounds. Choose
\[
 t_J(z)\ge(J*T)(z),\qquad b_\omega(z)\ge(\omega*T)(z),\qquad
 t_D(z)\ge\sum_x J(x)(u\cdot x)^2T(z-x),
\]
where $t_D$ is used only for $z\ne0$ with $u=z/|z|$. In Appendix~\ref{sec:wide}
we use mass and symmetry for the unknown convolution with $\omega$.
In \sect{sec:arithmetic} we use both constraints in dimension $7$. Write
\begin{align*}
 j^*(z)&=\Gamma t_J(z)+b_\omega(z),\\
 g^*(z)&=\Gamma t_D(z)+\min\big(b_\omega(z),m_2\sup_x\bar T(x)/d\big),\\
 Z^*(z)&=\min\{|z|^2\bar B(z),2g^*(z)+j^*(0)/d\}\quad (z\ne0),
               \qquad Z^*(0)=0,\\
 C^*(z)&=j^*(z)/3+Z^*(z)/12,\qquad I(z)=\Gamma t_J(z)/3 .
\end{align*}
When an upper bound on $|z|^2$ is unavailable we use just the second
option in $Z^*$. Then
\begin{equation}\label{eq:intercept}
           \frac{|z|^2B(z)}{\theta}\le Z^*(z),\qquad
           \frac{C(z)}{\theta}\le C^*(z)-(1-1/\theta)I(z).
\end{equation}
To see this, $j/\theta\le\Gamma J/\theta+\omega$, so
\[
        (j*T)(z)/\theta\le j^*(z)-(1-1/\theta)\Gamma t_J(z)
\]
with the same upper bound $t_J(z)$ in both occurrences. Moreover by symmetry
$\sum_{x\ne0}(u\cdot x)^2\omega(x)/|x|^2\le m_2/d$, giving
$(j_u*T)(z)/\theta\le g^*(z)$. Apply \eqref{eq:C} and \eqref{eq:dir}.

The subtractions after rescaling require a check. If $A'\ge0$,
$b'\ge\underline b'\ge0$ and $A'I(z)\ge\underline b'$, then
\begin{equation}\label{eq:cut}
                 (A'C(z)-b')/\theta\le A'C^*(z)-\underline b'.
\end{equation}
This follows immediately from \eqref{eq:intercept}. We use the following
three instances.
\begin{center}
 \begin{tabular}{@{}llll@{}}
 \toprule
 Quantity&Site&$A'$&$\underline b'$\\
 \midrule
 $K_*$ & $z\ne0$ & $1$ & $|z|^2\underline\tau(z)/4$\\
 $L^{[2]}$ & $0$ & $1-f_0$ & $f_0\underline v$\\
 $P_2$ & $z\ne0$ & $1-f_0$ & $|z|^2\underline\tau(z)/2+f_0\underline B(z)$\\
 \bottomrule
 \end{tabular}
\end{center}
By weakening the unscaled inequality first we may use the same lower
bound on $f_0$ in both places in each row. Outside the finite table we
set unused subtractions to zero.

In the order $E_2$, \eqref{eq:L2}, \eqref{eq:P2}, divide both sides by
$\theta$ and apply these rules. In positive terms use $C^*,Z^*$ for
$C/\theta,|\cdot|^2B/\theta$, and $\bar B$ for $B/\theta$. Combine the
resulting bound on $L^{[2]}/\theta$ with unscaled pointwise upper bounds
on $L_2$. Proceed likewise for $\ell_2/\theta$. Each term of \eqref{eq:vv}
contains exactly one quantity of second-moment type. For the separate
return term one can also bound $\sum_z\ell_2(z)B(z)/\theta$ by
$\sum_z\ell(z)Z^*(z)$. This gives an upper bound on $v_0/\theta$.
If this bound is strictly smaller than $m_2$, then $\theta>1$ would imply
\[
            m_2=\theta^{-1}\sum_x|x|^2\eps(x)
                         \le v_0/\theta<m_2,
\]
a contradiction. Hence $\theta=1$. Only after this check do we use
the resulting bounds without scaling in $v_1$ and in \eqref{eq:phasecost}
for dimension $7$.

\section{Bounds for the three tests}\label{sec:gap}

We now specify the constants in \eqref{eq:testform}.
The two estimates \eqref{eq:Ge} and \eqref{eq:Goff} distinguish
neighbors, where the leading term is obtained, from the other sites,
where the two tests will absorb the cost of multiple connections.

\subsection{Coefficients of the principal term}

Assume $s_y\le1/32$ for all $y\ne0$, where $s_y$ is the probability of
connection with any direct edge forbidden. Put $s:=\sig(k)>0$ and use
$w$ from \eqref{eq:w}. We seek $\gamma>0$, $c_*\ge0$ and a function $b_*$
satisfying
\begin{align}
 \gamma&\le D(pg-qG_e),\label{eq:gamma}\\
 q\sum_{|y|_1\ge2}w(y)G_y&\le c_* D_{\off}(k)-s b_*(s),&
 D_{\off}(k)&:=\sum_{|y|_1\ge2}w(y)\tau(y)^2.\label{eq:wG}
\end{align}
These coefficients are local to the infrared argument. For $d\ge8$ use
\eqref{eq:gammageneral} and \eqref{eq:wideG} with $c_*=c_0=.52,\ b_*=0$.
We now describe the choice for $d=7$.

Take $p_-\le p\le p_+$, $u_-\le u=t-p\le u_+$, $\ell_t\le t\le r_t$,
$q_-:=1-p_+,\ q_+:=1-p_-$. Bars denote upper bounds. By \eqref{eq:Ge}
and \eqref{eq:eta} we may take
\begin{equation}\label{eq:gminus}
 \begin{gathered}
 \bar b_e:=\bar U(e)-p_-,\qquad
 \alpha_-:=p_-/(14q_+),\qquad
 s_+:=u_+/q_-,\\
 g_-:=p_-(1-\bar b_e/2)+\alpha_-\ell_t\le g,\qquad
 N_+:=p_+s_++c_0s_+^2,\\
 \gamma:=14[p_-+\alpha_-\ell_t-p_+^2\bar b_e/2-q_+N_+]
                                   +p_-(2u_--q_+\bar b_e)_+ .
 \end{gathered}
\end{equation}
Here we check $0\le\bar b_e<2,\ s_+\le1/32$ and $\gamma>0$.
When $p_-=p_+=p$ we also have $\gamma\le14(p g_- -q G_e)$.

Represent an orbit by listing the nonzero absolute coordinates in
decreasing order as a string of digits. Let \(\zeta\) bound \(\tau(y)\)
on \(|y|_1\ge2\) outside the three orbits \(2,11,111\). Set
\begin{equation}\label{eq:price}
 B_1(x):=\tfrac{18}{49}(1+c_0 x)^2,\quad
 \rho_0:=(14p_+^2)^2,\qquad
 c_1:=q_+B_1(\zeta),\quad c_2:=3q_+\rho_0/7 .
\end{equation}
Take \(c_*=c_1+c_2\). We may round \(c_1,c_2\) upwards.
For $y=2,11,111$ the orbit $\cO_y$ has size
$14,84,280$, respectively. Take $h_y=1,2,3$ and $r_y=1,2,0$, respectively,
the latter counting the common neighbors of the roots. Write
$u_y:=\bar\tau(y)$ and define
\begin{align}
 d_y&:=\begin{cases}
  p_-[1-(1-p_-)(1-p_-^3)^{11}],& y\in\{2,11\},\\
  p_-^3(2-p_+^2),& y=111,
 \end{cases}\notag\\
 \mathcal V_y&:=\frac{14 h_y}{14-h_y}(d_y-\bar U(y)/14)_+^2,\notag\\
 S_y&:=q_-|\cO_y|\left\{\tfrac37(2\mathcal V_y-r_y p_+^4)
                    -[B_1(u_y)-B_1(\zeta)]_+ u_y^2\right\}.\label{eq:saving}
\end{align}
Check $u_y,\zeta\le1/32$ and $S_y\ge0$ on each parameter rectangle.
We may round \(d_y\) and \(S_y/|\cO_y|\) downwards. In
\eqref{eq:gminus} we may increase \(s_+,\bar b_e\) and round
\(\gamma\) downwards.
The bound $\mathcal V_y$ is admissible in \eqref{eq:Goff}.
There are $h_y$ possible first steps $i$ on shortest paths, each with
$U_i(y)\ge d_y$. For the first two representatives the remaining distance
is one. Besides the single edge there are $12$ three-step square detours,
at most one of which is lost on deleting the origin. The others are
edge-disjoint. For the third representative the remaining distance is two
and there are two edge-disjoint paths of length two. Apply Cauchy--Schwarz
separately to these $h_y$ entries and the other $14-h_y$ entries of
$U_i(y)-U(y)/14$. The two group sums have opposite signs and equal absolute
values. This gives the stated variance bound.

Take
\begin{equation}\label{eq:bstar}
 \begin{split}
 b_*(s):={}&S_2(4-14s)_+ + S_{11}(2-s)_+ + S_{111}(3-3s)_+\\
          &-c_2[14t^2+2(\bar v-1)] .
 \end{split}
\end{equation}
To prove \eqref{eq:wG}, insert \eqref{eq:am} in \eqref{eq:Goff}. Its first
term is at most $B_1(\tau(y))\tau(y)^2$. The cost of replacing the coefficient
by $B_1(\zeta)$ has been deducted in \eqref{eq:saving}. The terms $i=j$
in the sum of $N_{ij}^2$ give $r_y p^4$, also deducted there.
For the remaining terms use $N_{ij}\le p^2\tau(j-i)$, put $z:=j-i$,
and use $i,j-y\in\nn$. Weight by $w$ and extend the sum to all $y$ to
bound this contribution before its coefficient by
\[
 \rho_0\sum_{z\ne0}(J^{*2}*w)(z)\tau(z)^2
      \le \rho_0[D_{\off}(k)+s(14t^2+2(v-1))].
\]
We have retained \(t^2\) in \eqref{eq:bstar} because its coefficient
will combine with \(14c_*t^2\) in the first test of \eqref{eq:strict}.
Here $J^{*2}*w=w+(1-\la(k)^2)(1-w)\le w+2s$.

It remains to bound $w(y)/s$ from below on the three orbits. Let
$a_i':=1-\cos k_i$, with mean $s$. For $2$ use
$1-\cos(2k_i)=4a_i'-2(a_i')^2$ and $\sum_i(a_i')^2\le(7s)^2$.
For $11$ and $111$ expand the product of $1-a_i'$ over two or three distinct
coordinates. The mean of $a_i'a_j'$ over distinct indices is at most $s^2$
by Cauchy--Schwarz. The cubic term in $w$ is nonnegative. This gives
the three positive parts in \eqref{eq:bstar} and proves \eqref{eq:wG}.

\subsection{Two test functions}

Return to $7\le d\le10$. For $0\le f\le w$ constant on $\nn$,
\eqref{eq:lower}, \eqref{eq:gamma}, \eqref{eq:wG} and positivity of $G_y$
at nonzero non-neighbors give
\begin{equation}\label{eq:testlead}
    -(Q f)(0)\ge\gamma f(e)+s b_*(s)-c_*D_{\off}(k)+\xi K F_f .
\end{equation}
For $d=7$ write $\calD(s)$ for the right side of \eqref{eq:cost} or the
value computed from upper bounds on its arguments, with the right limit
at zero. For $d\ge8$ use an upper bound on $v_1$ as a constant $\calD(s)$.
Both choices are nonincreasing by \lemr{le:phase}. Assume
\begin{equation}\label{eq:budget}
              1-c_*\sup_{y\ne0}T(y)/3\ge\beta.
\end{equation}
Then $w$ and $w(1-c_*T/3)$ are both admissible tests in \eqref{eq:cost}.

Combining \eqref{eq:cost} and \eqref{eq:testlead} gives
\eqref{eq:testform} with
\begin{equation}\label{eq:defineerror}
                      \mathcal E(s)=b_*(s)-\calD(s).
\end{equation}
In dimensions eight through ten we will bound the maximum
in \eqref{eq:strict} by its first entry from below. In dimension seven
we will use both entries.
\subsection{Six steps of smoothing in dimension seven}

Suppose $\tau\le b\delta+zJ*\tau$ with $b,z\ge0$. Iterating six times gives
$\tau\le P_6+W_6$, where
\[
 P_6=b\sum_{j=0}^5 z^j J^{*j},\qquad W_6=z^6 J^{*6}*\tau .
\]
The function \(F_6(u,v')=u^2-(u-v')_+^2\) is nondecreasing in both
nonnegative arguments. Hence
\(\tau(x)^2\le W_6(x)^2+F_6(\bar\tau(x),\bar P_6(x))\).
Since $\wh W_6=z^6\la^6 X\ge0$, we have $\widehat{W_6^2}(k)\ge0$ and
\[
 \sum_x w(x) W_6(x)^2\le\sum_x W_6(x)^2=z^{12}(J^{*12}*B)(0).
\]
Adding in the omitted nonnegative terms for \(W_6\), using \(w(x)\le s|x|^2\)
for the other term and recalling the support of \(P_6\), we obtain for \(s\ge s_0>0\)
\begin{equation}\label{eq:high}
 \frac{D_{\off}(k)}s\le
    \frac{z^{12}\overline{(J^{*12}*B)}(0)}{s_0}+
    \sum_{2\le|x|_1<6}|x|^2 F_6(\bar\tau(x),\bar P_6(x)).
\end{equation}

\subsection{Excluding a subcritical upper endpoint}

Take \(p=\pu\) and assume \(X\le Y\). This test does not use the
contraction or the moment estimates. Put \(f=1-\tau\), so
\(Qf=\chi^{-1}\1-\delta\) and
\[
 F_f(i,S)=b(i,S)-\tau^{-S}(i,0),\qquad b(i,S)=\E[|\CC_i^{-S}|]/\chi.
\]
This is nonpositive on \(\xi_0\). On \(\xi_*\) we will use the fact
that \(S\) contains a neighbor of \(i\).

\begin{prop}\label{pr:end}
Let \(g_-\le g\), \(g_-\ge0\), \(\gamma\le D(pg_--qG_e)\), and suppose
\begin{equation}\label{eq:endG}
 q\sum_{|y|_1\ge2}G_y\le W_*'.
\end{equation}
If \(t\le r_t\) and
\[
   [1+p(B(e)-2t)]/(1+p)\le\beta_*\le1,\qquad
   1-r_t-q^2\beta_*\ge0 ,
\]
then
\begin{equation}\label{eq:end}
       1-\chi^{-1}\ge Dg_-(1-r_t)-\beta_*[q(Dg_- -\gamma)+W_*'] .
\end{equation}
\end{prop}
\begin{proof}
If \(u\in S\) is a neighbor of \(i\), then \(b(i,S)\le\beta_*\).
Indeed the full cluster of \(i\) contains \(\CC_i^{-u}\) and, when
\(iu\) is open, also \(\CC_u^{-i}\). Both deleted clusters are
independent of this edge and have equal means. For a point in their
intersection, take paths to it from each endpoint avoiding the other.
Stop the second path where it first hits the first. The branch point
is neither \(i\) nor \(u\). Three-arm BK bounds the expected intersection
size by \(\chi[B(e)-2t]\). Thus
\[
 \chi\ge(1+p)\E[|\CC_i^{-u}|]-p\chi[B(e)-2t],
\]
which proves the claim.

On \(\xi_*\) write \(n=n_i(S)\ge1\). If \(i\adj0\) and \(0\notin S\),
then \(F_f(i,S)\le\beta_*-p\le q\beta_*\). If \(i\adj0\) and \(0\in S\)
then \(n\ge2\), since the initial cluster that marked \(i\) avoided
\(0\) and supplies another neighbor. Thus at neighbors we can use
\(q^{2-n}\beta_*\) as an upper bound on \(F_f\), and at other nonzero
vertices \(q^{1-n}\beta_*\). By \eqref{eq:mainid}, \eqref{eq:weighted}
and \eqref{eq:endG},
\[
       1-\chi^{-1}\ge Dg(1-t)-Dq^2\beta_*(g+G_e)-\beta_*W_*' .
\]
Replace \(t\) by \(r_t\) and then \(g\) by \(g_-\), using the sign of
its coefficient. Now \(Dq(g_-+G_e)\le Dg_--\gamma\), giving \eqref{eq:end}.
\end{proof}

In dimension seven use \eqref{eq:gminus} and take
\begin{equation}\label{eq:upperW}
 \begin{aligned}
 W_*'&=c_1(\bar v-1-14\ell_t^2)+c_2(\bar v-1)
                      -\sum_{y\in\{2,11,111\}} S_y,\\
 \beta_*&=[1+p(\bar B(e)-2\ell_t)]/(1+p)
 \end{aligned}
\end{equation}
with upward rounding allowed. To see \eqref{eq:endG}, repeat the proof
of \eqref{eq:wG} with constant weight one. The terms with \(i\ne j\)
in the sum of \(N_{ij}^2\) contribute at most \(c_2(v-1)\) after
multiplication by \(3q/7\), and \(c_1\) pays only for non-neighbors.

\section{Finite estimates in dimensions eight through ten}\label{sec:wide}

Put \(A=1.19\). We prove Proposition~\ref{pr:tests} on four closed
intervals \(l\le p\le P_+\). In dimension eight split
\([\pb,\pu]\) at \(.06855\). In dimensions nine and ten use the
whole interval. We use the same bounds at \(p=\pb\) as under \(X\le Y\),
but the justification of the first step is different.

\subsection{Walk estimates}

Let \(M_n=J^{*n}(0)\). For \(i=0,\ldots,d\) let \(a_{n,i}\) count
walks of length \(n\) to a specified point with \(i\) coordinates equal
to one and all others zero. Starting with \(a_{0,i}=\1_{\{i=0\}}\),
compute for \(n\ge1\)
\begin{equation}\label{eq:walkwide}
  a_{n,i}=\frac{2n}{n+i}\big[i a_{n-1,i-1}+(d-i)a_{n-1,i+1}\big],
          \qquad M_n=a_{n,0}/D^n .
\end{equation}
Ignore terms with coefficient zero. Each walk has \((n+i)/2\)
positive steps. Mark one, move it to the end and delete it.
There are \(n\) ways to reinsert the marked step and reflection handles
a predecessor with a negative coordinate.

For \(n\ge224\), in dimensions \(8,9,10\), respectively, we use
\begin{equation}\label{eq:tail8}
  \int|\la|^n\le C_d' n^{-d/2},\qquad
                (C_8',C_9',C_{10}')=(6,12,24).
\end{equation}
On \(|\la|\le .88\) the contribution is at most \(.88^n\). The other
two regions contribute equally. On \(\la>.88\) put
\(u_i=2\sin(k_i/2)\). Then \(\sig=|u|^2/(2d)\), and the Jacobian factor is
\[
 \prod_i(1-u_i^2/4)^{-1/2}
    \le(1-d\sig/2)^{-1/2}\le e^{25\sig/4}.
\]
Use \(-\log(1-x)\le x/(1-x)\) in the last step. Extending the Gaussian
integral to \(\R^d\) bounds \(n^{d/2}\int|\la|^n\) by
\[
 n^{d/2}(.88)^n+2\left(\frac{d}{2\pi}\frac{n}{n-25/4}\right)^{d/2}.
\]
Both terms decrease for \(n\ge224\). At \(224\), bound the first by
\(.01,.1,.25\), respectively. In each case the second is less than
\(C_d'\) minus that bound, by \(\pi>3.14\) and squaring.

For \(1\le j\le3\) put
\[
 G_{j,n}=\sum_{m\ge0}\binom{m+j-1}{j-1}M_{m+n},
                 \qquad G_{0,n}=M_n .
\]
Take \(N=224\) in dimension eight and \(N=227\) in nine and ten.
Use \eqref{eq:walkwide} up to \(N\) and
\[
 G_{j,N}\le
 \frac{C_d'(1+(j-1)/N)^{j-1}}
 {(j-1)!(d-2j)(N-2)^{(d-2j)/2}}.
\]
Indeed the binomial coefficient is at most
\((m+N)^{j-1}(1+(j-1)/N)^{j-1}/(j-1)!\). Only even \(m+N\)
contribute. Compare the resulting decreasing power with the integral
from \(N-2\), with mesh two. All the displayed bounds are rational.
Compute the other upper bounds backwards by
\(G_{j,n}=G_{j-1,n}+G_{j,n+1}\), starting with \(j=1\) at each \(n\).

\subsection{Spatial recursion}

For the rest of this appendix round walk and convolution columns
upwards to multiples of \(10^{-18}\), starting with \(M_n\) and \(G_{j,N}\).
For the scalar bounds use multiples of \(10^{-6}\), writing
\(\lceil\cdot\rceil_6,\lfloor\cdot\rfloor_6\) for upward and downward
rounding. Set \(q_l=1-P_+\) and
\begin{align*}
 u_l&=\lfloor q_l[1-(1-l^3)^{D-2}]\rfloor_6,\qquad
 \ell_t=\lfloor l+u_l\rfloor_6,\\
 \Delta&=\left\lfloor Dl u_l+
 q_l(1-3P_+-Du_l)(D-2)\left(1-\frac{(D-2)P_+}{3}\right)
                 \frac{l^3}{1+P_+^2}\right\rfloor_6,\\
 z&=\left\lceil\frac{DP_+}{1+(D-1)P_+^2+\Delta}\right\rceil_6,
 \qquad b=\lceil 1-z\ell_t\rceil_6 .
\end{align*}
After forbidding the direct edge there are \(D-2\) edge-disjoint
square detours, so \(u_l\le t-p\). Both factors in parentheses in
the expression for \(\Delta\) are nonnegative. Apply \eqref{eq:delta}
and \eqref{eq:basic}. The coefficient of \(J*\tau\) is increasing in
\(p\) with this fixed \(\Delta\). Off the origin we may increase it
to \(z\), and at the origin \(b+zt\ge1\). Thus \(\tau\le b\delta+zJ*\tau\).

Let \(V_{j,i,n}\) bound \(J^{*n}*\tau^{*j}\) at the origin for \(i=0\)
and on \(|x|_1\ge2\) for \(i=1\). At neighbors use the origin with
one extra step. Set \(V_{0,0,n}=M_n\). To compute \(V_{0,1,n}\), let
\(b_{n,i}\) bound \(J^{*n}\) on \(|x|_1=i\). Use \(b_{n,0}=M_n\),
\(b_{n,1}=M_{n+1}\), zero beyond \(n\), and for \(2\le i\le n\)
\[
 b_{n,i}=\max\left\{b_{n-1,i+1},
     \frac{k b_{n-1,i-1}+(D-k)b_{n-1,i+1}}{D}\right\},
                   \qquad k=\min(i,d).
\]
There are at most \(k\) neighbors closer to the origin, so the two
extremes suffice. Take \(V_{0,1,n}=\max_{i\ge2}b_{n,i}\).

For \(j=1,2,3\), in this order, take \(n=24,23,\ldots,0\). Use the
smaller of the following bounds whenever both apply,
\[
 \begin{array}{ll}
 b V_{j-1,i,n}+z V_{j,i,n+1} & (n<24),\\
 A^j G_{j,n}                 & (n\text{ even}).
 \end{array}
\]
The first follows by convolution. For the second, if \(X\le A/\sig\),
Fourier inversion bounds the column by
\(\int\la^n X^j\le A^j\int\la^n/\sig^j=A^jG_{j,n}\).
At \(p=\pb\), first convolve the spatial majorant in \eqref{eq:base}
with itself \(j\) times. The same conclusion follows since
\(\la^n/\sig^j\ge0\) and \((D-2)/(D-1)<A\).
Absolute integrability of the power series follows from \eqref{eq:tail8}.

\subsection{Local quantities}

In the following list round upper bounds upwards to six places at
each assignment. Use \(c_0=.52,\ h'=1.7,\ \Gamma=1.12,\ m_2=.275\).
With the index \(i=0\) suppressed, take
\[
 (\bar t,A_e,B_e,B_2,T_0,T_e,T_3)
     =(V_{1,1},V_{1,2},V_{2,1},V_{2,2},V_{3,0},V_{3,1},V_{3,3}),
            \qquad T_o=V_{3,1,1}.
\]
Here \(T_o\) uses all three indices. Put
\begin{equation}\label{eq:scalar}
 \begin{aligned}
  \bar b_e&=DP_+ A_e-l,& H_*&=B_e-\ell_t,\\
  R_2&=z^2(B_2-\ell_t^2),&
  \Phi&=z^3(T_3-3\ell_t/D+2\bar t^3),\\
  \bar\rho&=\max(T_e-2\ell_t,zT_o),&
  W&=1/(1-\bar\rho^2).
 \end{aligned}
\end{equation}
Write \(\bar v=1+R_2,\ R_0=\Phi+2R_2,\ R_d=\Phi+R_2\).
The following checks explain these choices.
\begin{enumerate}
\item Since \(r\le z(J*\tau-t\delta)\), we have \(v-1\le R_2\)
and \(r^{*3}(0)\le\Phi\). In expanding the third convolution power
use \((J^{*2}*B)(0)\ge1/D\).
Thus \(M(0)\le R_0\) and \(\tau*r*r\le R_d\), the latter because
its multiplier \(X(X-1)^2\) is nonnegative.
\item Check \(V_{1,1,0}\le1/32,\ V_{2,1,0}\le H_*\)
and \(V_{3,1,0}\le T_e\). At every nonzero site, \(B,H,T\) are then
bounded by \(B_e,H_*,T_e\), respectively. At neighbors \(M=T-B\le
T_e-2\ell_t\), and elsewhere off the origin \(M=B*r\le zJ*T\).
Check \(\bar\rho\le R_0,\ \bar\rho<1\) and \(T_e\le T_0\).
\item By \eqref{eq:u}, \(b_e=U(e)-p\le\bar b_e\). Check
\(\bar t-l\le q_l/32,\ DP_++P_+\bar t/q_l\le\Gamma\) and
\(DP_+\le h'[1-(1-l)^D]\). Thus \(s_y\le1/32\) for \(y\ne0\),
\(Dg\le\Gamma\), and \(h_p\le h'\).
\end{enumerate}
By \eqref{eq:gammageneral} we may use
\begin{equation}\label{eq:gamma8}
 \gamma=\left\lfloor D\left[l(1-P_+\bar b_e/2-(\bar t-l))
        -c_0(\bar t-l)^2/q_l\right]+l\ell_t\right\rfloor_6 .
\end{equation}
Here \(1-P_+\bar b_e/2-(\bar t-l)\ge0\) and \(\gamma>0\).

At \(p=\pu\) retain the upper bounds from the interval ending there
and replace \(l\) by \(\pu\) in the formulas for \(\ell_t,\bar b_e,\gamma\),
using the single rounding
\(\ell_t=\lfloor p+q[1-(1-p^3)^{D-2}]\rfloor_6\).
In \eqref{eq:end} take
\[
 g_-=p(1-\bar b_e/2),\qquad W_*'=c_0(R_2-D\ell_t^2),
 \qquad r_t=\bar t,\qquad
 \beta_*=\begin{cases}.945&d=8,\\1&d=9,10.\end{cases}
\]
Indeed \(g\ge g_-\) by \eqref{eq:eta}. By \eqref{eq:Ge},
\(D(pg_- -qG_e)\ge\gamma\), retaining \(p\ell_t\) from \(Dq\alpha t\).
The bound on \(W_*'\) follows from \eqref{eq:wideG}. Check
\(1+p(B_e-2\ell_t)\le(1+p)\beta_*\) and \(1-\bar t-q^2\beta_*>0\).

\subsection{Second moments and the four intervals}

Return to the full interval. By symmetry every nonzero orbit has
at least \(D\) sites, since \(2^i\binom di\ge D\) for \(1\le i\le d\).
Consequently \(\omega(x)\le m_2/D\). Put \(j_0=(\Gamma+m_2)T_e\).
Use the following bounds, rounding \(Z\) before computing \(C_*\),
\[
 Z=\left\lceil\frac{2(\Gamma+m_2)T_0+j_0}{d}\right\rceil_6,\qquad
 C_*=\left\lceil\frac{\Gamma+m_2}3
        \left(T_e+\frac{T_0-T_e}D\right)+\frac Z{12}\right\rceil_6 .
\]
Indeed \(C(0)/\theta\le j_0/3\), with a further subtraction of
\((1-1/\theta)\Gamma T_e/3\) allowed by \eqref{eq:intercept}.
In \eqref{eq:dir}, symmetry gives
\((j_u*T)(z')/\theta\le(\Gamma+m_2)T_0/d\). Thus
\(|z'|^2B(z')/\theta\le Z\), and separating the contribution of \(T(0)\)
in \eqref{eq:C} gives \(C(z')/\theta\le C_*\).

Take \(f_-=\lfloor Dl^2\rfloor_6,\ g_+=\lceil2DP_+^2\bar t\rceil_6\).
Starting with \(\mathcal L=\lceil(h')^2 R_2\rceil_6\), replace it
\(25\) times by
\[
 \left\lceil(1-f_-)\bar v-1+g_+ B_e+\mathcal L H_*+
                 \mathcal L^2\bar v/4\right\rceil_6 .
\]
Each iterate bounds \(L^{[0]}\) by \eqref{eq:L0}. Set
\begin{align*}
 \mathcal L_2&=\left\lceil(1-f_-)j_0/3-f_-+
       (1+h')\mathcal L(C_*+Z/4)/2+g_+(C_*+B_e/4)\right\rceil_6,\\
 P_*&=c_D[C_*(1+\mathcal L/2)^2+
        \mathcal L_2\bar v(1+\mathcal L)/4+g_+(C_*+\bar v/4)],\\
 \Lambda&=c_D[(1-f_-)\Phi-2f_-D\ell_t^2+
        \mathcal L R_d+\mathcal L^2 R_0/4+g_+\bar\rho].
\end{align*}
By \eqref{eq:E2} and \eqref{eq:L2}, \(\mathcal L_2\) bounds
\(L^{[2]}/\theta\). The subtraction uses \eqref{eq:cut} with
\((1-f_-)\Gamma T_e/3\ge f_-\) and \(v\ge1\).
Dropping the negative terms in \eqref{eq:P2} gives
\(c_DP_2/\theta\le P_*\). In \eqref{eq:massP} use \(v-1\ge D\ell_t^2\)
to get \(\|\lambda_*\|_1\le\Lambda\).
By \eqref{eq:ell}, with \(b'=\lceil P_+[(D-1)P_+-1]\rceil_6\),
the mass and scaled second moment of \(\ell\) are bounded by
\(l_0=\mathcal L+b'\) and \(l_2=\mathcal L_2+b'\).

By \eqref{eq:contraction} the row sums of \(V_0,V_1\) are at most
\(W,\bar\rho W\). With no further rounding except where indicated set
\begin{align*}
 X_*&=[(\Lambda+l_0)C_*+R_d P_*]W,\qquad
 Y_*=C_*[\Lambda R_d+l_0 R_0]W^2,\\
 p_0'&=X_*+l_2[B_e+R_0\bar v\bar\rho W]/4+2\bar\rho Y_*,\\
 p_1'&=\left\lceil\bar\rho X_*+l_2 R_0\bar v W/4+(1+\bar\rho^2)Y_*\right\rceil_6 .
\end{align*}
Then \(v_i/\theta\le p_i'\) for \(i=0,1\). In \eqref{eq:vv} the
reversed initial rows \(rH,rB\) have masses at most \(R_d,R_0\).
The terms with \(X_*\) come from \(I,II_{*,i}\), those with \(l_2\)
from \(II_{0,i}\). For \(III\) the two step counts have opposite
parities for \(i=0\) and equal parities for \(i=1\).

The frequency column below rounds down
\begin{equation}\label{eq:gap8}
             \gamma(1-c_0T_e/3)+c_0D\ell_t^2-p_1'-1/A .
\end{equation}
The last column rounds down the right side of \eqref{eq:end} minus
one, evaluated at \(\pu\). The other numerical bounds are rounded up.
\begin{center}
\small\setlength\tabcolsep{4pt}
\begin{tabular}{@{}rrrrrrr@{}}
 \toprule
 $d$&$\bar\rho$&$p_0'$&$p_1'$&$T_0$&Frequency&Endpoint\\
 \midrule
 8&.419716&.210014951&.142052&1.619660&.016750708&\\
 8&.443463&.244324393&.170868&1.650948&.013713721&.000868100\\
 9&.239684&.058338202&.027806&1.404268&.155821174&.003815403\\
 10&.166491&.028130149&.010729&1.306063&.179711020&.008176291\\
 \bottomrule
\end{tabular}
\end{center}
In every row \(p_0'<.275\), so \(\theta=1\) by Section~\ref{sec:moments}.
This proves \eqref{eq:posmom} since \(\Gamma=1.12\le1.13\).
The bound \(c_0T_e\le3\) gives \eqref{eq:budget} with \(\beta=0\).
Thus \eqref{eq:testform} holds with \(\mathcal E=-p_1'\).
Using the first entry of the maximum in \eqref{eq:strict} leaves
at least the margin in \eqref{eq:gap8}. The last column proves
\eqref{eq:exclusion}. This proves Proposition~\ref{pr:tests} for \(8\le d\le10\).

\section{Finite estimates in dimension seven}\label{sec:certificate}

Here the two classes of Appendix~\ref{sec:wide} would discard too much
spatial information. We keep all orbits up to a prescribed distance
and bound sums over the rest by combining a uniform estimate with a mass
constraint. We first describe the finite operations. The last subsection
gives the parameter cover and the resulting strict inequalities.

\subsection{Spatial tables and their exterior bounds}\label{sec:geometry}

In the tables, \(S,R\) are squared radii. Represent each orbit of signed coordinate permutations
by a nonnegative nonincreasing $7$-tuple. Its size is
\[
                      |\cO_x|=\frac{7!\,2^{\#\{i:x_i>0\}}}
                                               {\prod_a m_a!},
\]
where $m_a$ is the multiplicity of the coordinate value $a$, including zero.
Fix the two squared Euclidean radii
\[
                              S=16,\qquad R=36 .
\]

There are \(39\) and \(167\) representatives in the two balls,
including the origin. List in order of increasing squared radius, then
increasing \(\sum_i8^{x_i}\). With the origin at index zero the orbits
\(11,111,2\) have indices \(2,3,5\). We use one more class for the
exterior of each ball.

Use outward rounding in units of \(10^{-18}\) unless otherwise specified.
The endpoints of parameter intervals are rounded outwards before any
other operation. Integer products and sums are exact before division.
For subtraction use an upper bound on the minuend and a lower bound on
the subtrahend when an upper bound is wanted, and conversely. For
geometric means take the ceiling of the square root of the product of
the integer entries. Rounding a whole expression once is sufficient
when no intermediate rounding is specified.

\subsubsection*{Exterior representatives for walks}

For the walk estimates only, extend the table through squared radius
\(64\), giving \(546\) representatives. To bound a nonnegative mixture
of walk kernels on \(|x|^2>36\), take the largest upper bound on
\(37\le|x|^2\le64\). Indeed, starting outside the larger ball, reduce a
largest absolute coordinate by two and sort. The radius strictly decreases,
and at the first entrance into the larger ball the norm is greater than
\(8-2=6\).
This move cannot decrease $J^{*m}$. Conditional on the steps in other
coordinates and the number in the chosen coordinate, the latter coordinate
is a symmetric one-dimensional simple random walk. Its probabilities are
nonincreasing along each parity class on the nonnegative half-line.
Thus the maximum of the $379$ upper bounds controls any nonnegative mixture
of walk kernels on the entire exterior. This comparison is used only for
nonnegative mixtures. It requires no coordinate monotonicity of $\tau$.

Afterwards keep the \(167\) interior representatives and a single upper
bound on the exterior. In averaging over neighbors use this bound on
unlisted sites. For an exterior point all its neighbors have squared
radius at least \(\lceil(\sqrt{37}-1)^2\rceil=26\), so the maximum over
squared radii at least \(26\), including the exterior, suffices. Use zero
for any unavailable lower bound.

\subsubsection*{Averaging differences of two orbits}

For invariant $f$ write
\[
                         \mathsf A_f(x,y)=\E_{g'\in\cG} f(x-g'y).
\]
This matrix is symmetric. At the last coordinate of $x$ choose in turn
each distinct absolute coordinate remaining in $y$ and its sign, taking
zero just once. Recurse with the shorter sequences and combine multiplicities
after sorting the absolute differences. This lists every element of $\cO_y$
once. Check the sum of multiplicities against $|\cO_y|$.

Use this procedure for self-differences in the ball of squared radius
\(36\), and for every pair in the ball of squared radius \(16\).
Differences of squared radius greater than \(36\) receive the exterior
bound.

For nonnegative $f$ with nonnegative orbit bounds take
\[
                h(b)=\max_{|z|^2\ge b}\bar f(z),\qquad 0\le b\le R+1.
\]
If one or both representatives are unspecified use the following angular
estimate. Write $u:=|x|^2>0,\ v':=|y|^2>0$ and
$c:=|x\cdot g'y|/\sqrt{uv'}$. For $g',-g'$ the squared distances are
$u+v'\pm2c\sqrt{uv'}$ and $\E[c^2]=1/7$. Divide $[0,1]$ into $D':=32$
equal intervals with right endpoints $c_j:=j/D'$.
\begin{itemize}
\item For known $u$ and $v'\ge b$ the larger squared distance is at least
$u+b$, and the smaller is at least
\[
     \begin{cases}u+b-2c_j\sqrt{ub},&b\ge c_j^2 u,\\
                   u(1-c_j^2),& b<c_j^2 u .
     \end{cases}
 \]
by minimization over $\sqrt{v'}$. Use $b=S+1$ for a pair straddling the
smaller ball. With $b=0$ the other orbit is arbitrary. Both lower bounds
are then nondecreasing in $u$, allowing replacement of $u>R$ by $R+1$.
\item If $u,v'\ge b$, the larger squared distance is at least $2b$ and
the smaller at least $2b(1-c_j)$, by
$u+v'-2c\sqrt{uv'}=(\sqrt u-\sqrt{v'})^2+2(1-c)\sqrt{uv'}$.
Use $b=17$ when both representatives are outside the small ball and
$b=37$ when both are outside the large ball.
\end{itemize}
Round these lower bounds upwards and cap at $R+1$. Denote the sum of
the two corresponding values of $h$ by $f_j$. Then for any $a\ge0$,
\begin{equation}\label{eq:angle}
       \mathsf A_f(x,y)\le \tfrac12\max_{1\le j\le D'}
           \{ f_j+a(1/7-((j-1)/D')^2)\}.
\end{equation}
Before taking expectations one may add \(a(1/7-c^2)\) without
changing the mean. For definiteness take \(a\) equal to
\(n(f_{D'}-f_1)/8\), rounded down, for \(0\le n\le64\).
Start with the interval of integer indices \([0,64]\). At its lower
midpoint \(m\), compare the rounded upper bound at \(m\) and \(m+1\).
Keep the part through \(m\) if the former is no larger, and otherwise
the part starting at \(m+1\). Repeat to a single index.
Only validity of the chosen bound matters.

\subsubsection*{Integration using mass constraints}

For the restoration matrices keep the $38$ nonzero orbits in the smaller
ball and combine all other nonzero orbits into class $39$. Suppose we know
an upper bound on the mass of a nonnegative invariant measure and bounds
on its masses on the individual listed orbits. To integrate a nonnegative
column, sort the column entries in decreasing order and assign to each
class the smaller of its capacity and the remaining total mass. The last
class can have capacity equal to the entire mass bound and participates
in the same ordering. For each initial segment of the ordering this attains
the smaller of the total bound and the sum of capacities in that segment.
Summation by parts proves the upper bound on the integral.

For matrix entries $f(x-y)$, invariant inputs use the orbit matrix
$\mathsf A_f(x,y)$, with the size of the column orbit accounted for in
the mass. The exterior class uses bounds valid simultaneously for each
true orbit in that class. In lower bounds on nonnegative kernels use
zero if either orbit belongs to the exterior class. Reapplying the
comparison at each step to the true invariant rows or columns permits
iteration without assuming linearity of the bounding procedure.

\subsection{Spectral comparison and spatial recursion in dimension seven}\label{sec:fields}

Take $B_*:=1.037,\ Z_0:=3/10$. Use $P,Y$ from \eqref{eq:profiles},
so $P(-1)=1/B_*$. The initial case at $p=\pb$ uses only \eqref{eq:base}.
In the other two cases, the contact and upper endpoint tests, we assume
$X\le Y$ and have $Z_0\le q^{14}\le X$. We need upper bounds on the columns
\[
 V_{j,n}(x):=(J^{*n}*\tau^{*j})(x),\qquad
                0\le j\le3,\quad 0\le n\le24 .
\]

\subsubsection*{Truncated walk sums}

Put \(p_m=J^{*m}\) and \(N=6400\). For \(m\ge N\) the argument of
\eqref{eq:tail8} gives
\[
  p_m(x)\le\int|\la|^m\le .9^m+
     2\left(\frac7{2\pi(m-3)}\right)^{7/2}
       \le \frac{147}{50}m^{-7/2}.
\]
Indeed, on \(\la>.9\) the Jacobian factor is at most
\((1-7\sig/2)^{-1/2}\le e^{3\sig}\). Multiply by \(m^{7/2}\) and
use \(\pi>3.14\) and monotonicity from \(m=N\).
Write \(w_{j,m}=\binom{m+j-1}{j-1}\) for \(1\le j\le3\) and split
\[
 ( \la^n/\sig^j )^\vee(x)=
 \underbrace{\sum_{0\le m<N}w_{j,m}p_{m+n}(x)}_{T'_{j,n}(x)}
 +\underbrace{\sum_{m\ge N}w_{j,m}p_{m+n}(x)}_{E_{j,n}(x)} .
\]
For \(j=0\) use \(T'_{0,n}=p_n,\ E_{0,n}=0\).
As in Appendix~\ref{sec:wide} the parity restriction gives
\begin{equation}\label{eq:tail7}
 E_{j,n}(x)\le\frac{(147/50)(1+(j-1)/N)^{j-1}}
  {(j-1)!(7-2j)(79.98)^{7-2j}}\le E_j ,
\end{equation}
where \((79.98)^2\le N-2\) and
\[
 E_0=0,\qquad E_1=.000000000181,\quad E_2=.000001917,\quad E_3=.0184 .
\]
The same argument that gave \eqref{eq:walkwide} gives for nonnegative
coordinates and \(m\ge1\)
\begin{equation}\label{eq:walk7}
 p_m(x)=\frac{m}{7(m+|x|_1)}\sum_{i=1}^7 p_{m-1}(x-e_i).
\end{equation}
Close the \(546\) representatives under taking sorted absolute
predecessors. The set is finite since no coordinate ever exceeds eight.
Use integer lower bounds in units of \(10^{-50}\), starting from \(\delta\)
and rounding down in \eqref{eq:walk7}. The coefficients sum to at most
one, so at step \(m\) the error is at most \(m\) units. Compute through
\(m=N+23\). Each site is zero at one parity, so one may update the
other parity in place.

Compute \(T'_{j,0}\) by summation. With the cutoff on \(m\) rather than
on \(m+n\), Pascal's identity gives the exact update for \(0\le n<24\)
\[
 T'_{j,n+1}=T'_{j,n}-T'_{j-1,n}+w_{j,N-1}p_{N+n}.
\]
Apply it to the rounded walk probabilities without further rounding.
The result is the same as summing their positive linear combination
directly.

\subsubsection*{The profile and the frequency bands}

At \(p=\pb\) use \((12/13)^j(T'_{j,n}+E_j)\) by \eqref{eq:base}.
For the other two tests let \(a_{j,m}\) be the coefficient of \(v^m\)
in \(P(v)^j/(1-v)^j\). The first 126 coefficients are computed by
raising the polynomial to the \(j\)-th power and taking \(j\) successive
partial sums. Check their nonnegativity and \(a_{j,0}\ge Z_0^j\).
Since \(P^j-1.1^j\) has a zero of order at least three at one, the
coefficients agree with \(1.1^jw_{j,m}\) for \(m\ge126\).
In particular \(Y^j\pm Z_0^j\) give nonnegative walk mixtures.
Termwise inversion is justified by the integrable majorant
\(C(1-|\la|)^{-3}\). Thus
\begin{equation}\label{eq:poly7}
 \begin{aligned}
  (\la^nY^j)^\vee&=D_{j,n}+1.1^j E_{j,n},\\
  D_{j,n}&=1.1^j T'_{j,n}
      +\sum_{m<126}(a_{j,m}-1.1^jw_{j,m})p_{m+n}.
 \end{aligned}
\end{equation}
Compute the finite correction exactly from the rounded walk probabilities,
then round down to a single \(10^{-50}\) unit. As \(D_{j,n}\) itself has
nonnegative coefficients, the error for either finite sum in these
units is at most
\[
 1+1.1^3(N+24)N\binom{N+1}{2}\le2\cdot10^{18}.
\]
Widen by this amount before passing to outward bounds in units of
\(10^{-18}\), replacing a negative lower bound by zero. In taking upper
bounds one may use the next grid point even at equality.

For \(\la^n(1-\la^2)Y^j\), subtract the two finite parts first. The
remaining term is nonnegative and satisfies
\begin{equation}\label{eq:diff7}
 1.1^j(E_{j,n}-E_{j,n+2})
 \le 2(1.1)^j(E_{j-1}+w_{j,N-1}\cdot1.41\cdot10^{-13}).
\end{equation}
Indeed a single shift leaves \(E_{j-1,n}+w_{j,N-1}p_{n+N}\) by Pascal's
identity, and \(p_{n+N}\le1.41\cdot10^{-13}\). Use the upper bounds
\(3.19\cdot10^{-13},\,2.6378\cdot10^{-9},\,1.281753\cdot10^{-5}\)
in increasing order of \(j\). The \(Z_0^j\) terms are finite walks.

Finally, since the cube is increasing,
\begin{equation}\label{eq:phi7}
       r^{*3}(0)=\int(X-1)^3\le\int(Y-1)^3 .
\end{equation}
Use upper bounds including tails for the cubic and linear terms in the
expansion on the right, and the lower bound without a tail for the
quadratic term.

\subsubsection*{Spatial columns inside and outside the ball}

When $Z_0\le X\le Y$, put $\psi_x(k):=\E_{g'\in\cG}[\cos(k\cdot g'x)]$.
Write $X^j$ as $(Y^j+Z_0^j)/2$ plus a remainder. Then
\begin{equation}\label{eq:bands}
 V_{j,n}(x)\le\frac12\left\{
   [\la^n(Y^j+Z_0^j)]^\vee(x)
       +\int |\la|^n|\psi_x|(Y^j-Z_0^j)\right\} .
\end{equation}
The first term is a nonnegative walk mixture and admits the exterior
comparison of Section~\ref{sec:geometry}. For the second, at odd powers use the
geometric mean of the bounds for the two adjacent even powers. At even
powers take $W:=\la^n(Y^j-Z_0^j)\ge0$. By Cauchy--Schwarz and group invariance,
\begin{equation}\label{eq:cs}
      \int|\psi_x|W\le
          [W^\vee(0)\E_{g'\in\cG} W^\vee(x-g'x)]^{1/2}.
\end{equation}
The second factor inside the square root is $\int\psi_x^2 W$. Take the
difference of two independent group images and use invariance to fix one.

For \(|x|^2\le36\), enumerate all \(x-g'x\), using the exterior
bound when necessary since \(W\) is a nonnegative walk mixture.
For \(|x|^2>36\) use \eqref{eq:angle} with both squared radii at
least \(37\). For \(|x|^2\le16\) improve \eqref{eq:cs} by writing
\[
  \la^n=\sum_{a=n,n+2,\ldots,22}\la^a(1-\la^2)+\la^{24}
\]
for even \(n\le24\), applying it separately to each term and adding
the results. These multipliers are nonnegative but their inverse
transforms may take negative values. Here \(|x-g'x|^2\le64\).
For each difference subtract a lower bound on the finite part at
\(a+2\) from an upper bound at \(a\). Beyond squared radius \(36\)
use zero for the former and the maximum through \(64\) for the latter.
Use the separate upper bound on the tail difference in \eqref{eq:diff7}.
All factors under square roots are nonnegative integrals.

As a first check, at \(p=\pb\) the bound on \(V_{1,0}(e)\) is at most
\(.094\). Under \(X\le Y\), use \eqref{eq:basic} with \(\Delta=0\) to obtain
\begin{equation}\label{eq:tcap}
 t\le\frac{14\cdot.08}{1+13\cdot.08^2}(J^{*2}*\tau)(0)
 \le\frac{14\cdot.08}{1+13\cdot.08^2}\int\la^2Y\le .094 .
\end{equation}
The last comparison uses the bound at the origin from \eqref{eq:poly7}.
Thus \(0\le u=t-p\le1/50\) in all three cases.

\subsubsection*{From the walk bounds to the spatial columns}

Work on \(p_-\le p\le p_+\), \(u_-\le t-p\le u_+\), and write
\(q_-=1-p_+,\ q_+=1-p_-\). Increase \(u_-\) to at least
\(q_-[1-(1-p_-^3)^{12}]\), rounded down, by the square detours.
Take \(\ell_t=p_-+u_-\). As in Appendix~\ref{sec:wide}, use
\begin{equation}\label{eq:strong7}
 \begin{aligned}
 \Delta&=14p_-u_-+
       q_-(1-3p_+-14u_-)\frac{12(1-4p_+)p_-^3}{1+p_+^2},\\
 z&=\frac{14p_+}{1+13p_+^2+\Delta},\qquad b=1-z\ell_t .
 \end{aligned}
\end{equation}
Round \(z\) upwards before computing \(b\), and then round \(b\) upwards.
The factors in \(\Delta\) are nonnegative. The inequality
\(\tau\le b\delta+zJ*\tau\) follows from \eqref{eq:basic}.

Start the columns at the preceding walk bounds. Use \(V_{1,0}(0)=1\)
and \(V_{1,0}(e)=V_{1,1}(0)\le p_++u_+\). At neighbors one may
always use the origin bound at the next index. Make this replacement
whenever it improves the walk bound. For each \(j=1,2,3\)
in turn, round its array up to multiples of \(10^{-13}\),
then improve the upper bounds by
\begin{equation}\label{eq:sweep}
  V_{j,n}\le bV_{j-1,n}+zV_{j,n+1},\qquad
  V_{j,n}=J*V_{j,n-1}
\end{equation}
where the indices exist. First use the second rule simultaneously for
\(1\le n\le5\) on the \(167\) listed sites, then the first for
\(n=23,\ldots,0\) everywhere. At each update round up to the same
coarser grid and keep the smaller bound. Repeat at most \(200\) times,
stopping if the first six columns no longer change. Each update is
valid on its own.

Write \(H_n=J^{*n}*H\), \(M_n'=J^{*n}*M\), and
\(r_n=J^{*n}*r=V_{1,n}-p_n\). Initialize \(H_{10}\le V_{2,10}\)
and \(M_{10}'\le V_{3,10}\). Work backwards through \(n=9,\ldots,0\),
first for \(H\), then for \(M\), using
\begin{align*}
 H_n&\le\min\{V_{2,n},\,zV_{2,n+1},\,br_n+zH_{n+1}\},\\
 M_n'&\le\min\{V_{3,n},\,zV_{3,n+1},\,bH_n+zM_{n+1}'\}.
\end{align*}
These follow by convolution from \(r\le\tau,\ r\le zJ*\tau\) and
\eqref{eq:strong7}. In \(r_n\) use a lower bound on the walk probability.
Round upwards to multiples of \(10^{-13}\) in this step as well.
Revert to \(10^{-18}\) for subsequent tables.

\subsubsection*{Lower bounds and subtraction}

Let \(\underline\tau(0)=1,\ \underline\tau(e)=\ell_t\).
At distance \(n=|x|_1=2,3\) there are \(k=n!/\prod_i |x_i|!\)
shortest paths. The position of an edge on a shortest path is fixed by
its distance from the origin. Two distinct paths differ in at least two
positions, so their union contains at least \(n+2\) edges.
Inclusion-exclusion at \(p_-\) gives the lower bound
\[
 \underline\tau(x)=p_-^n\left(k-\binom k2p_+^2\right)
\]
rounded down. Set it to zero elsewhere. Take
\(\underline r=\underline\tau-\delta\),
\(\underline H=\underline\tau*\underline r\) rounded down on the smaller
ball and zero outside, and \(\underline B=\underline\tau+\underline H\).
The convolution is just a finite sum over the six nonzero orbits at
distance at most three.

Use \(\bar\tau=\bar V_{1,0}\),
\(r_t=\min(p_++u_+,\bar\tau(e))\) and reduce \(u_+\) to at most
\(r_t-p_-\). Take \(\Phi\) from \eqref{eq:phi7} under \(X\le Y\).
In the initial test take \(\Phi=z^3\bar V_{3,3}(0)\) since \(r\le zJ*\tau\).
Write \(N_2=\tau*r*r\). Starting with the preceding columns, keep the
smaller bound at each of the following steps, in order,
\begin{align*}
 H&\le V_{2,0}-\underline\tau,&
 B&\le H+\tau,\\
 F&\le\min\{H-\underline r,zH_1-(1-b)\underline r\},&
 J*B&\le H_1+V_{1,1},\\
 M&\le V_{3,0}-\underline B,& M(0)&\le\Phi+2(\bar v-1),\\
 N_2&\le\min\{z^2V_{3,2},M-\underline H,zM_1'-(1-b)\underline H\},&
 N_2(0)&\le\Phi+\bar v-1 .
\end{align*}
Here \(\bar v=\bar B(0)\). In \(z^2V_{3,2}\) round up after each
multiplication by \(z\). The subtractions use \(F=H-r,\ N_2=M-H\).
For the other bounds use \(\tau\le b\delta+zJ*\tau\) in \(H=\tau*r\)
and \(M=\tau*H\), and \(r\le zJ*\tau\) in \(N_2\).
Finally bound \(T\) by the smaller of \(V_{3,0}\) and \(M+B\),
and \(J*T\) by \(V_{3,1}\), \(M_1'+J*B\) and, on listed sites,
the neighbor average of \(\bar T\).

Bound \(U\) by the three estimates in \eqref{eq:u}, using \(h_{p_+}\)
since \(h_p\) is nondecreasing by the geometric sum formula. Compute
\(\bar L\) from \eqref{eq:lcap}, rounding \(\bar U^2\) upwards and
\(p_-^2\) downwards in the neighbor subtraction. Use the total mass bound
\(h_{p_+}^2(\bar v-1)\). On the \(38\) listed nonzero orbits improve
\(\bar U\) once by \(U\le r+L*\tau/2\) from \eqref{eq:E}, using orbit
integration. Then recompute \(\bar L\) there.

\subsection{Rational arithmetic for moments, transitions and frequencies}\label{sec:arithmetic}

\subsubsection*{Bounds on the initial rows}

Take the following bounds with \(\Gamma,g_+\) rounded up and \(f_-\)
rounded down,
\[
       \Gamma=14(p_++p_+r_t/(14q_-)),\quad
                f_-=14p_-^2,\quad g_+=28p_+^2 r_t .
\]
Then $\Gamma\ge14g$, $f_0\ge f_-$ and $g_0\le g_+$. Use $f_-$ for $f_0$
in the subtractions and in $1-f_0$. Take $t_J(z)$ from Section~\ref{sec:fields}
using the upper column for $J*T$. For $0<|z|^2\le R$ take
\[
         t_D(z)=\frac{\sum_i z_i^2[\bar T(z+e_i)+\bar T(z-e_i)]}{14|z|^2}.
\]
Outside use $1/7$ times the maximum of $\bar T$ at squared radii at least $26$.

To control $(\omega*T)(z)$ use uniformity of $\omega$ on each orbit.
For $0<|x|^2\le S$ take $\nu_x\ge\mathsf A_T(z,x)$, and for the other
nonzero orbits take a uniform bound $\nu_\infty$. For $z=0$ use $\bar T$
directly. For $|z|^2>S$ one can use the last row of the orbit matrix.
For any $b\ge\nu_\infty$ one may take
\begin{equation}\label{eq:dualomega}
          b_\omega(z)=m_2 b + m_0
                   \max_{0<|x|^2\le S}[|x|^2(\nu_x-b)]_+ .
\end{equation}
The bound $\nu_x$ is at most $b$ plus the maximum in \eqref{eq:dualomega}
divided by $|x|^2$, so the two constraints following \eqref{eq:theta}
apply. Try each entry of this row at least $\nu_\infty$ as $b$, including
$\nu_\infty$ itself. Also take the minimum with $m_2$ times the bound from
\eqref{eq:angle} with the second orbit arbitrary.
Use these bounds in \eqref{eq:intercept}, rounding \(Z^*,C^*\)
upwards. For the subtractions compare with \(I\) before rounding.
For \(L\) use the orbit capacities \(|\cO_x|\bar L(x)\) and start
with total mass \(h_{p_+}^2(\bar v-1)\). At each step, integrate the
rows of the orbit matrices for \(B,H\) against these bounds. Let
\(b_{\rm all}\) be the largest of the bounds on \(L*B\), including
the origin. Update the total by \eqref{eq:L0} with \(b_{\rm all}\)
in place of \(b_{\ne0}\), keeping the smaller bound. Stop at equality,
which occurs within \(48\) steps. Denote the resulting bound by
\(\bar L_0\). Integrating \(C^*+Z^*/4\) against the same row gives a
bound on \(E_2/\theta\) by \eqref{eq:E2}. Use \eqref{eq:L2} and
\eqref{eq:cut} to bound \(L^{[2]}/\theta\) by \(\bar L_2\).
For \(L_2/\theta\) take capacities \(|x|^2|\cO_x|\bar L(x)\).

For each listed \(z\ne0\) use \(B(z)=F(z)+2\tau(z)\) in \eqref{eq:P0},
giving
\[
 \bar P_0(z)=(1-f_-)\bar F(z)-2f_-\underline\tau(z)
       +\overline{(L*H)}(z)+\bar L_0 b_{\rm all}/4+g_+\overline{(J*B)}(z).
\]
Let \(R_P\) bound \(\sum_z r(z)P_0(z)\) by \eqref{eq:massP}, with
\(\Phi\) for \(r^{*3}(0)\), \(\underline v=\underline B(0)\) in
the subtraction and the origin included in the supremum of \(M\).
Integrate \(\bar N_2\) against \(L\) for the convolution term.
By \eqref{eq:rtilde} the total and the individual orbit masses of
\(\lambda_*\) are bounded respectively by
\[
 \frac{3}{91}\left(12R_P+14r_t\bar P_0(e)\right),\qquad
 \frac37|\cO_z|\kappa(z)\bar\tau(z)\bar P_0(z).
\]
Here and below we use \(r_t\) for the upper bound at a neighbor.

Let \(c_{\rm all}\) bound \(\sup_z(L*C^*)(z)\) by the same rule as
for \(b_{\rm all}\). For \(z\ne0\), \eqref{eq:P2} gives
\begin{align*}
 P_2(z)/\theta\le{}&
  (1-f_-)C^*(z)-|z|^2\underline\tau(z)/2-f_-\underline B(z)
    +\overline{(L*C^*)}(z)+\tfrac14\overline{(L_2*B)/\theta}(z)\\
 &+\tfrac14(\bar L_0 c_{\rm all}+\bar L_2 b_{\rm all})
       +g_+\big[(J*C^*)(z)+\overline{(J*B)}(z)/4\big].
\end{align*}
Use \eqref{eq:cut} for the first three terms, dropping the subtractions
outside the smaller ball. For \(\lambda_0\) multiply the mass and
capacities of \(L\) by \(.87\), then add \((13p_+-1)p_+\) to the
total and to the neighbor capacity. Do the same for the total of
\(\ell_2/\theta\) starting from \(\bar L_2\), using the capacities
of \(\lambda_0\) multiplied by \(|x|^2\).

\subsubsection*{Transition matrices and series}

Take \(p_a=p_-\) and \(e'=0,1\), corresponding to \(\cA,\cA_a\).
For the row at \(z\), use the capacity
\[
 |\cO_x|\big(\kappa(x)\bar\tau(x)-e'p_-\1_{\nn}(x)\big)
                  \overline{\mathsf A_B}(z,x).
\]
To bound its total, write
\[
 \widetilde r-a^{(e')}=\tfrac{12}{13}(r-a^{(e')})
                         +\tfrac1{13}(t-e'p_-)\1_{\nn}.
\]
Thus the total is at most
\[
 \frac{12}{13}\big[\bar M(z)-14e'p_-\,\underline{(J*B)}(z)\big]
       +\frac{14}{13}(r_t-e'p_-)\overline{(J*B)}(z).
\]
Drop the subtraction in brackets in the exterior class.
For \(\cA_a h'\) with \(h'\ge0\) also apply the bound for \(\cA\)
after multiplying the neighbor entry of \(h'\) by
\((r_t-p_-)/r_t\), and take the smaller value in each row.
This is valid since \(t-p_-\le t(r_t-p_-)/r_t\).

For \(R_{\iota,e'}\) replace the orbit average in the capacity by
\(\bar F'(x)\), where \(F'=H,B\) for \(\iota=*,0\), respectively.
With \(\bar V=\bar N_2(0),\bar M(0)\), respectively, take total
\[
 \frac{12}{13}\big[\bar V-14e'p_-\,\underline{F'}(e)\big]
       +\frac{14}{13}(r_t-e'p_-)\bar F'(e).
\]
All these bounds use the smaller ball. In forming capacities one may
round the factor preceding the orbit average upwards first.

For two nonnegative columns \(u_0,u_1\) we need upper bounds on
\[
 x=V_0u_0+V_1u_1,\qquad y=V_1u_0+V_0u_1.
\]
Start at the upper column for \(u_0\) and repeat the two updates
\(y\gets u_1+\cA x,\ x\gets u_0+\cA y\), using the preceding bounds
and orbit integration. Stop when the new upper column for \(x\)
equals the previous one. The resulting pair bounds every finite
partial sum by induction in the two recursions and hence bounds the
displayed series. For rows \(E=\lambda_\iota V_0,\ O=\lambda_\iota V_1\)
start with \(\lambda_\iota\) and repeat
\(O\gets E\cA,\ E\gets\lambda_\iota+O\cA\).
For a row \(\mu\), bound the total of \(\mu\cA\) by integrating
the row totals of \(\cA\) against \(\mu\). Its capacity at \(x\)
is \(|\cO_x|\kappa(x)\bar\tau(x)\) times the integral of
\(\overline{\mathsf A_B}(\cdot,x)\) against \(\mu\).
Check equality of both totals and capacities. In each calculation
the stopping criterion holds within \(40\) iterations.

Apply the column calculation with \(u_1=0\) to the terms in
\eqref{eq:mm} and to \(I_{\iota,e'}\) in \eqref{eq:vv}.
For \(K_*/\theta\) use \eqref{eq:cut} on listed orbits and
\(C^*\) elsewhere. For the other terms put \(D'=\cB\ell_2^\top/4\),
extending this column to the origin by the same sum, and take
\[
 u_0=(O\cC)^\top+\1_{\{\iota=*\}}c_D P_2,\qquad
 u_1=(E\cC)^\top+\1_{\{\iota=0\}}D'.
\]
Indeed, by \eqref{eq:vv} and the symmetry of \(\cC\),
\begin{align*}
 II_{\iota,0}+III_{\iota,0}&=R_{\iota,0}x+\1_{\{\iota=0\}}D'(0),\\
 II_{\iota,1}+III_{\iota,1}&=R_{\iota,1}y .
\end{align*}
Divide each input of second-moment type by \(\theta\) as in
Section~\ref{sec:moments}. First verify the contraction and
\(m_+\le .0177\), which require no moment estimates. Then verify
\(v_0/\theta<.227\), so \(\theta=1\).
Finally \(\cB D_*=14p_-W(J*B)\) in \eqref{eq:mm}. Round
\(k'=(.6-\bar H(e))/\bar B(e)\) downwards, check \(k'>0\), and
use \(W\le C^*(e)+\bar B(e)(1+k')/(4k')\) by \eqref{eq:phasecost}.

\subsection{The parameter cover and the three tests}\label{sec:sevencover}

For the initial test take \(p=1/13\) and the whole interval
\(0\le u\le .02\) of \eqref{eq:tcap}. At \(p=.0797\) divide this
interval at \(.00710,.00820,.00870\) for the endpoint test.
For the contact test take twelve consecutive closed strips, starting
at \(1/13\), with right endpoints given by
\[
 10^{-5}(7700,7715,7735,7760,7790,7820,7855,7890,7920,7945,7960,7970).
\]
In each strip keep the endpoints \(0,.02\) for \(u\) and make the
following additional cuts.
\begin{center}
\begin{tabular}{@{}rl@{}}
\toprule
 Strip numbers & Interior values of \(10^5u\)\\
\midrule
 \(1,2,3,4,6\)&\(695\)\\
 \(5,7,8\)&\(695,795\)\\
 \(9\)&\(640,795\)\\
 \(10,11\)&\(640,743,795\)\\
 \(12\)&\(640,743,795,820\)\\
\bottomrule
\end{tabular}
\end{center}

On each rectangle use \eqref{eq:gminus}--\eqref{eq:saving}, taking
\(\zeta\) to be the maximum of \(\bar\tau\) on the indicated orbits,
including the exterior class. Round \(s_+,c_1,c_2\) upwards and
\(\gamma,d_y,S_y/|\cO_y|\) downwards. For the endpoint test evaluate
the right side of \eqref{eq:end} using \eqref{eq:upperW}, rounding
\(\beta_*\) upwards, and subtract one. This needs only the spatial
columns and the bounds on \(U\). For the other two tests check
\eqref{eq:budget} using the largest nonzero-site bound on \(T\).

Write \(L_s\) for the sum of the three positive-part terms in
\eqref{eq:bstar}. On a frequency interval \([s_0,K]\) use
\(\overline{\calD}(s_0)=\bar q_*+\cP_{s_0}(\bar v_1,\bar m_-)\),
rounding the second term upwards, with value \(\bar v_1\) at zero.
For \(s_0>0\) let \(H^+(s_0)\) denote the right side of
\eqref{eq:high}, rounding each coefficient \(bz^j\) upwards before
multiplication by the walk bound. Round the term at each site upwards
before summing and \(z^{12}\bar V_{2,12}(0)\) upwards before division.
Then the left side of \eqref{eq:strict} minus its right side is at least
\begin{equation}\label{eq:certfinal}
 \begin{aligned}
 &\gamma+L_K-2c_2(\bar v-1)-\overline{\calD}(s_0)-1/P(1-K)\\
 &\quad+\max\left\{14c_1\ell_t^2-c_*\gamma\bar T(e)/3,\
                         -c_*H^+(s_0)-14c_2 r_t^2\right\}.
 \end{aligned}
\end{equation}
Omit the second entry at \(s_0=0\). In the first entry the two
terms involving \(t^2\) combine to \(14c_1t^2\) before we use
\(t\ge\ell_t\). All other replacements follow from monotonicity.

Starting at \(s_0=0\), take the largest \(K>s_0\) on the grid
\(j/16384\), \(0\le j\le32768\), for which \eqref{eq:certfinal}
exceeds \(10^{-5}\). For fixed \(s_0\) the expression is nonincreasing
in \(K\), so bisection suffices. Set \(s_0=K\) and repeat to \(2\).
The resulting counts and minimum margins, rounded down, are
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
 Test & Parameter rectangles & Frequency intervals & Minimum margin\\
\midrule
 Initial & \(1\)&\(5\)&\(.00001003222\)\\
 Contact & \(35\)&\(567\)&\(.00001001290\)\\
 Endpoint & \(4\)& &\(.00020304309\)\\
\bottomrule
\end{tabular}
\end{center}
For example, the smallest contact margin occurs on
\[
 p\in[.0796,.0797],\quad u\in[0,.0064],\quad
 s\in[5019/16384,31687/16384].
\]
On the initial and contact rectangles the upper bounds, rounded up,
satisfy
\[
 \rho\le .7331213015,\qquad m_+\le .0175168732,\qquad
 v_0/\theta\le .2206701702,\qquad T(0)\le2.0845848555.
\]

\begin{proof}[Completion of the proof of Proposition~\ref{pr:tests}]
The estimates for \(8\le d\le10\) were proved in Appendix~\ref{sec:wide}.
In dimension seven \(\Gamma=14p_++p_+r_t/q_-<1.13\), since
\(p_+\le.0797\) and \(r_t\le p_++1/50\). The contraction and the
bounds on \(m_+\) and \(v_0/\theta\) give \(\theta=1\) by
Section~\ref{sec:moments}. Increasing the coefficient of \(J\) to
\(1.13\) decreases the positive part in \eqref{eq:posmom}, proving
that estimate. By \eqref{eq:budget} both tests satisfy
\(\beta w\le f\le w\), so \eqref{eq:testform} follows from
\eqref{eq:defineerror}. The frequency margins prove \eqref{eq:strict},
and the endpoint margin gives \eqref{eq:exclusion} since
\(-(Q(1-\tau))(0)=1-\chi^{-1}\).
\end{proof}

\section*{Computation and formal verification}
\addcontentsline{toc}{section}{Computation and formal verification}

We verified Theorem~\ref{th:main} and Theorem~\ref{thm:A} in Lean~4 with Mathlib.
For the proofs and the code for Appendices~\ref{sec:wide}
and~\ref{sec:certificate}, see the
\ifx\LeanURL\empty GitHub repository\else\href{\LeanURL}{GitHub repository}\fi.

\section*{Declaration on the use of AI}
\addcontentsline{toc}{section}{Declaration on the use of AI}
The results of this paper were obtained through interaction with generative AI. We take full responsibility for them and for the final manuscript.

\section*{Funding}
The National Natural Science Foundation of China supported
Tianyi Bai (Grant Nos.\ 12595284, 12595280, and 12501195) and
Yuval Peres (Grant No.\ W2531011).

\end{document}